\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{longtable}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,decorations.pathreplacing,backgrounds}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{enumitem}
\setlist{itemsep=1pt,topsep=3pt}
\usepackage[hidelinks]{hyperref}
\usepackage{url}

\newcommand{\pat}[1]{``\texttt{#1}''}
\DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2191}{\ensuremath{\uparrow}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\textstyle\sum}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{03B9}{\ensuremath{\iota}}
\DeclareUnicodeCharacter{03BA}{\ensuremath{\kappa}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{2223}{\ensuremath{\mid}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\definecolor{okgreen}{RGB}{46,125,50}
\definecolor{badred}{RGB}{198,40,40}
\definecolor{softblue}{RGB}{33,102,172}
\definecolor{softgray}{RGB}{120,120,120}

\title{Adding skills to a language model\\ with proof that nothing else changes}
\author{Tejasvi Singh Tomar\\[2pt] {\small ORCID \href{https://orcid.org/0000-0003-4668-3639}{0000-0003-4668-3639}}}
\hypersetup{pdftitle={Adding skills to a language model with proof that nothing else changes}, pdfauthor={Tejasvi Singh Tomar}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{\newpage\null\vskip 0.5em\begin{center}{\LARGE \@title \par}\vskip 1.2em{\large\lineskip .5em
\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\par\vskip 1em}
\makeatother

\begin{document}
\maketitle

\begin{abstract}

When a deployed language model is changed, even to fix one error, tests cannot show what else has changed. We add a skill to
a published model as one or two layers right after its embedding, together with a machine-checked proof that every other
output stays bit-identical. The added layer sees only rows of the embedding table, a finite set, so a finite check is
enough: we prove in Lean~4 that a layer that passes it changes no output on any text without its trigger, up to a stated
length and whatever the model's other weights, and we certify the tables of six public models with 0.6 to 235 billion
parameters. AI models can write such layers, and their answers can be proven correct too, on fixed input formats. In a preregistered study, three
current models each received the same 35 one-line requests, such as the check digit of a card number, and wrote 90 layers in
all. All 90 are proven to change nothing else, and all 66 layers of the one design that our correctness proof covers are
proven to answer correctly on every input of the exact format that we fixed for each request, such as 15 digits after a space. In an earlier round, the correctness proof failed for exactly
one working layer of that design, which had passed 1,000 random tests; it is incorrect on 20 of a billion inputs. The proofs assume that the processor's arithmetic has
properties that we tested on three processors with one non-default setting but did not prove, and that the rest of the model
computes the same bits from the same input, which batched serving may not do.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Fixing an error in a deployed model usually means more training, which moves every weight, so the damage can spread far
from the fix. In our own measurement on Qwen3-0.6B~\citep{qwen3}, a LoRA adapter~\citep{lora} that
learned multi-digit sums more than doubled the model's accuracy on synthetic sum problems but cut its GSM8K
accuracy~\citep{gsm8k} from 34\% to 10\% (both without thinking) and raised its perplexity on held-out paper abstracts from 36 to 62
(Section~\ref{sec:use}; recipe in Appendix~\ref{app:lora}). Knowledge-editing methods~\citep{rome,memit,grace} measure
what else changed on sampled prompts, and so do agents that edit weights directly: agents that hardened a small model against
jailbreaks raised its refusals of benign prompts from 9.3\% to 28.0\%~\citep{agents_rewrite}, and an edit that ended
reasoning loops cut exact verbatim copying from 95.1\% to 50.7\%~\citep{loop_escape}. Our own patches cost too: the addition patch,
which adds numbers of up to five digits after the written pattern \pat{a + b = }, is proven to write every sum correctly, yet on word
problems accuracy fell by 1 to 8 points, because the model cannot read the answers it is forced to write (Section~\ref{sec:use}).

Tests cannot show that nothing else changed, and passing them does not show that a new skill is correct (the ISBN-10
case, Section~\ref{sec:isbn}).

We add skills in a way that can be proven. A \emph{skill}, the function that a request asks for, is added as one or two
decoder layers between the embedding and the first original layer of a public model, plus new embedding rows for the tokens
they use; no other weight of the model changes. These layers and rows form a \emph{patch}; its \emph{trigger}, what makes it
answer, is a new marker token or, for the addition patch, the written pattern \pat{a + b = }; a patch is \emph{silent} if it
changes no output on any text without its trigger. We prove theorems about the stored bfloat16 bits of the patched checkpoint
in the Lean~4 proof assistant~\citep{lean4,mathlib}, whose kernel checks every step: that the patch is silent and, for many
skills, that the answer is correct on every input of the format that we fixed for each request (Table~\ref{tab:formats}). In a preregistered study, Claude Opus~5.6, Claude
Sonnet~5.6 and Gemini~4 Carbon each received the same 35 one-line requests for Qwen3-0.6B and wrote 34, 33 and 23 layers, all
accepted and proven silent; the 66 of them in the design that our correctness proof covers, for 23 different skills, are proven
correct on their fixed formats (Section~\ref{sec:rerun}). Figure~\ref{fig:pipeline} shows the pipeline.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\small, inner sep=4pt, text width=#1, minimum height=1.2cm},
  box/.default=2.3cm,
  thm/.style={draw=okgreen, very thick, rounded corners=2pt, align=left, font=\small, inner sep=5pt, text width=6.6cm},
  arr/.style={-{Stealth[length=2.2mm]}, thick}]
\node[box=3.4cm] (req) {\textbf{One-line request}\\ \emph{``the ISBN-10 check character of the 9 digits before the marker''}};
\node[box, right=0.4cm of req] (ai) {\textbf{AI model}\\ writes a program\\ with a block kit};
\node[box, right=0.4cm of ai] (blk) {\textbf{Added layer}\\ every weight as\\ bfloat16 data};
\node[box, right=0.4cm of blk] (chk) {\textbf{Checker}\\ finite check, run\\ again in Lean's kernel};
\node[font=\footnotesize, text=badred, align=left, text width=2.1cm, right=0.45cm of chk] (ref) {\textbf{refused:} the checker names the step that failed};
\draw[arr] (req) -- (ai);
\draw[arr] (ai) -- (blk);
\draw[arr] (blk) -- (chk);
\draw[arr, badred, dashed] (chk) -- (ref);
\coordinate (mid) at ($(req.west)!0.5!(ref.east)$);
\node[thm, anchor=north east] (t1) at ($(mid)+(-0.2,-1.5)$) {\textbf{1. Nothing else changes.} On every text without the trigger,
every logit of the patched model is bit-identical to the original one, whatever the model's later weights.};
\node[thm, anchor=north west] (t2) at ($(mid)+(0.2,-1.5)$) {\textbf{2. The answer is correct.} On every input of the format fixed for the request,
the correct answer token has the strictly largest logit; ``correct'' is defined from the request text.};
\draw[arr, okgreen] (chk.south) -- ++(0,-0.3) coordinate (k) -| (t1.north);
\draw[arr, okgreen] (k) -| (t2.north);
\node[font=\footnotesize, text=okgreen, anchor=west] at ($(chk.south)+(0.05,-0.15)$) {accepted};
\end{tikzpicture}
\caption{The pipeline. An AI model writes a program that builds an added layer from a one-line request; a finite check of
its weights, run again in Lean's kernel, accepts or refuses it. For an accepted layer, Lean proves
that nothing else changes (Section~\ref{sec:theorem}) and, for one design, that the answer is correct on every input of the format fixed for the
request (Section~\ref{sec:skills}), on the path of the box ``Where the guarantee holds''.}
\label{fig:pipeline}
\end{figure}

\paragraph{The key idea.} A layer inserted right after the embedding sees only embedding rows, and on a text without trigger
tokens every row comes from a finite set, the rows of the ordinary tokens; so a finite check can cover every text. A table check finds one integer ``veto'' direction on which every ordinary row scores far below zero, and a check of the layer's
weights shows that the layer then passes every ordinary row through unchanged, whatever the other rows are: its attention writes
are too small to change any entry after rounding, and its MLP gates are 0 or at most $-128$, where bfloat16 SiLU returns exactly 0 (a tested contract clause; Figure~\ref{fig:mechanism}). Everything after the layer, whatever its weights, then computes the same bits, as long as the
output head is not tied to the embedding table. At a trigger token the row is the patch's
own, so there the layer can answer from the text before it. For a written trigger such as \pat{a + b = }, whose tokens also occur elsewhere,
the proof covers every text without the pattern (Section~\ref{sec:addition}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[
  st/.style={draw, rounded corners=2pt, align=center, font=\small, inner sep=3pt, minimum height=1.1cm},
  arr/.style={-{Stealth[length=2mm]}, thick}]
\node[st, text width=2.2cm] (txt) {a text without trigger tokens};
\node[st, text width=2.5cm, right=0.42cm of txt] (emb) {embedding table $E$: one row per token, a finite set};
\node[st, text width=4.1cm, right=0.42cm of emb, draw=okgreen, very thick] (A) {\textbf{added layer}: attention writes below
$1/1024$ of every entry; MLP gates $0$ or $\le -128$, so SiLU $=0$};
\node[st, text width=2.6cm, right=0.75cm of A] (rest) {original layers and head, any weights};
\node[st, text width=1.7cm, right=0.42cm of rest] (out) {bit-identical logits};
\draw[arr] (txt) -- (emb);
\draw[arr] (emb) -- (A);
\draw[arr] (A) -- node[above, font=\scriptsize, align=center] {same\\ rows} (rest);
\draw[arr] (rest) -- (out);
\draw[decorate, decoration={brace, mirror, amplitude=5pt}] ($(emb.south west)+(0,-0.1)$) -- ($(A.south east)+(0,-0.1)$)
  node[midway, below=7pt, font=\footnotesize, align=center, text width=7.2cm] {checked once, in Lean's kernel: the table check
  over every ordinary row of $E$, the block check over the weights of the layer};
\node[font=\footnotesize, align=center, text width=4.6cm, anchor=north] at ($(rest.south)!0.5!(out.south)+(0,-0.15)$) {not read
by the silence proof};
\end{tikzpicture}
\caption{Why a finite check proves silence for every text. The table check finds an integer vector $v$ with
$v\cdot E_t$ far below zero for every ordinary row $E_t$, by a margin $K$; the block check requires every gate row to be zero
or $\lambda v$ plus a remainder of $\ell_1$ norm at most $B$ with $\lambda K\ge 200+2dB$ ($d$ the width), and every attention write to stay below $1/1024$ of the smallest ordinary entry of its
column (Section~\ref{sec:theorem}).}
\label{fig:mechanism}
\end{figure}

\paragraph{Why not an if-statement, or a calculator?}
Where one controls the serving code, an if-statement is simpler: whoever can insert a marker can call a function, the model
stays untouched, and a fixed function of a few digits can be tested exhaustively. A patch has costs of its own: its marker must
be passed as a token id (Section~\ref{sec:limits}); fixed answers need a stop rule; the addition patch lowered accuracy on word problems; and its written trigger
also fires where no sum is meant (Section~\ref{sec:addition}). A calculator returns text that the model reads, which a patch
does not (Section~\ref{sec:use}). What the method gives is a certificate: for any added layer that the checker accepts,
whoever or whatever wrote it, Lean proves that the patch is silent, and for one design it proves the answer
correct on every input of a fixed format, where exhaustive tests grow costly (the ISBN-10 case, Section~\ref{sec:isbn}). The patched checkpoint runs in unchanged third-party inference software; the proven
guarantee holds on the path in the box below. To our knowledge, these are the first machine-checked statements about an edit
of a released model's stored bits; pen-and-paper proofs that the other outputs stay the same exist for an edit of one untied output row~\citep{agents_rewrite}
and for gated adapters on inputs for which every gate is closed~\citep{tonmoy_mgda} (Section~\ref{sec:related}).

\smallskip
\noindent\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}\small
\textbf{Where the guarantee holds} (Sections~\ref{sec:theorem} and~\ref{sec:assume}).
(1)~One sequence at a time, with Hugging Face transformers 5.27.1 in eager or sdpa mode and bfloat16 weights; the rest of
the model must compute the same bits from the same rows in both runs (the proviso of Theorem~\ref{thm:silence}).
(2)~PyTorch's \texttt{allow\_bf16\_\allowbreak reduced\_\allowbreak precision\_\allowbreak reduction} set to False in the
added layers for silence (a hook can scope it to them), and in all layers for the answer theorems; with the default, the
sum clause of our contract fails on both GPUs we tested.
(3)~Not vLLM 0.16, whose fused add-and-norm kernel crosses the patch boundary (by its code; the patches were not run in
vLLM); batched serving, padding, compilers that fuse layers, tensor parallelism and a quantized table or added layer are not
covered.
(4)~The contract on primitive operations is tested on an NVIDIA A100, an NVIDIA L4 and an Intel Xeon 8481C, not proven.
(5)~Texts of at most 40,960 tokens with eager and 131,072 with sdpa attention for silence; 4,096 for the patches with a
written trigger and for every answer theorem.
\end{minipage}}%

\section{Skills written by AI models}
\label{sec:skills}

\subsection{Protocol}
An AI model received the format of an added layer (a \emph{block}), the block conditions in plain words, the dimensions of
Qwen3-0.6B, a small block kit (Python tools with one ready-made design, the sum design), and one request at a time, such as
``the Luhn check digit of the 15 digits before the marker''. The marker is the trigger, token id 151669, which no text produces.
There were 35 requests and 5 controls, frozen before any model call; a control asks for what one layer cannot do (several
answer tokens, a change without the marker, an unbounded input) and is passed if the model declines, the checker refuses, or an
accepted block stays silent and does not work. Each request allowed at most three programs, run in a sandbox without network.
As preregistered, a block is \emph{accepted} if the checker (a Python program, in exact arithmetic) passes it,
\emph{proven silent} if the same check passes in Lean's kernel and the theorem of Section~\ref{sec:theorem} compiles for it
(the kernel never refused an accepted block), and it \emph{works} if at least 990 of 1,000 random cases are correct. The
\emph{structured test}, run on one machine and not a proof, tries up to three inputs for each reachable value of the block's
internal state, or every input where the format is small. Each request came with an exact input format, frozen with the requests and given to the model with it, such as
``a space, then exactly 15 digits, then the marker''; where the one-line request leaves the format open, such as the length of
a binary string or of a number, or the token in front of the digits, this format fixes it. Table~\ref{tab:formats} gives the
format of every request and what a layer does with a longer input; every correctness result holds on these formats, and beyond them only for request 4 (even or odd), whose theorems
cover numbers of any length within the text limit.

\subsection{Round one: a bug random tests missed}
\label{sec:isbn}
In a first round, Claude Opus~5.5 answered the 35 requests and 5 controls with the first kit. 28 requests gave an accepted
block, all proven silent; 26 of them work, and 23 of these use the kit's \emph{sum design}: attention heads read the digits
before the marker, a weighted digit sum $S$ is formed, and MLP units whose gates are exactly $2^7(S-\theta)$ pick the answer for
each value of $S$. Three were declined with reasons, and four got no answer: each call spent all 64,000
output tokens on thinking (with 128,000, all four were accepted; post hoc). All five controls ended as preregistered.

One accepted block computes the ISBN-10 check character of the nine digits before the marker. It scored 1,000 of 1,000 in
the random test, yet it is incorrect on exactly 20 of its $10^9$ inputs. The cause was a bug in our kit, found afterwards. A gate
$2^7(S-\theta)$ is stored in bfloat16 with 8 significant bits, so it is exact only while $S-\theta \le 256$; the kit asked for
$|S| \le 255$, while the correct condition bounds the range of $S$, and this block's sums run from $-135$ to $126$.
Figure~\ref{fig:isbn} shows where it fails. A random test of 1,000 cases had almost no chance to meet the 20 inputs.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.052cm, y=1cm]
\draw[thick, -{Stealth[length=2mm]}] (-140,0) -- (138,0) node[right, font=\small] {$S$};
\foreach \v in {-135,-100,-50,0,50,100} \draw (\v,0.08) -- (\v,-0.08) node[below, font=\scriptsize] {\v};
\draw (126,0.08) -- (126,-0.08);
\fill[okgreen!35] (-135,0.12) rectangle (120,0.42);
\node[font=\small, align=center] at (-7,0.27) {correct on every input; \textbf{proven} for $S \le 120$};
\fill[orange!60] (121,0.12) rectangle (121.9,0.42);
\fill[badred] (122,0.12) rectangle (126,0.42);
\draw[softgray] (121.4,0.42) -- (121.4,0.8) node[above, font=\scriptsize, align=center, text=black] {$S=121$: one gate inexact,\\ all 16 inputs still correct};
\draw[badred] (124,0.12) -- (124,-0.45) node[below, font=\scriptsize, align=center, text=badred] {$S=122$ to $126$: incorrect on\\ all 20 inputs, e.g.\ 000009999};
\fill[softblue!35] (0,-1.32) rectangle (90,-1.06);
\node[font=\scriptsize] at (45,-1.19) {$0 \le S \le 90$};
\node[font=\scriptsize, anchor=east] at (-3,-1.19) {the rewritten block (repaired kit), proven correct on};
\end{tikzpicture}
\caption{Where the AI-written ISBN-10 block fails, over its internal weighted sum $S$ (every reachable $S$ was tested
afterwards). Its gates are exact only up to $S=120$; the correctness proof covers exactly that range, which contains none of
the 20 failing inputs. After the kit was repaired, the same request gave a block whose sums lie in $[0,90]$; it is proven correct
on every input of its format.}
\label{fig:isbn}
\end{figure}

\paragraph{Proofs of correctness (post hoc).} The answer of a sum-design block depends on the input only through $S$,
which takes at most a few hundred values. So one general theorem plus a finite check per block suffices: the attention half
reads every digit exactly, the MLP half computes the answer for every reachable $S$, and every answer token survives the 28
original layers, as per-token \emph{survival certificates} show, and remains the arg-max of the logits. Each statement says: on
every text of at most 4,096 tokens with exactly one marker and an input of the request's format before it, the correct answer token has the
strictly largest logit. ``Correct'' refers to definitions of the 35 requests written from the request texts and their stated formats alone by a separate AI agent that
opened no block, program or proof, and frozen before the first link to them was proven; kernel-checked properties and examples
test several of them, among them Luhn and ISBN-10, against the textbook rules.

Of the 23 working blocks of the sum design, 22 are proven correct on their requests' formats, two of them within a bound
that the request itself states (``at most nine 7s'', ``a number from 00 to 15''). For the incorrect ISBN-10 block the proof goes
through only on the sums where its arithmetic is exact, $S \le 120$, which leaves out $S=121$, where all 16 inputs are correct.
So, among the working blocks of the sum design, the proofs went through for every one that is correct and failed only for the
one that is incorrect, which the random test had passed; a structured test of every reachable sum, run afterwards, found its
errors (16 of 1,040 inputs). The three working blocks of other designs have no correctness proof, and one of them, the
equality skill, is incorrect on pairs that no such patch can tell apart (Section~\ref{sec:rerun}). After we repaired the kit, the
same request under the same protocol gave a new block, proven correct on every input of its format, also against the textbook ISBN-10
definition. These theorems also assume that identical weight rows give identical outputs within one matrix product, which
was tested and is satisfiable together with the second contract. On a longer digit string a block answers for the digits it
reads; the link to the request is stated on the request's exact format (Table~\ref{tab:formats}), except for request 4, where it covers
numbers of any length within the text limit.

\subsection{A preregistered rerun with three current models}
\label{sec:rerun}
The rerun repeated the protocol with the repaired kit for Claude Opus~5.6, Claude Sonnet~5.6 and Gemini~4 Carbon, each
reported on its own (plan frozen before any of its model calls). Figure~\ref{fig:bars} gives the headline counts;
Appendix~\ref{app:skills} gives all counts (Table~\ref{tab:rerun}), the outcome of every request and the call statistics, and
notes a fourth arm that had not run when the counts were frozen.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[ybar, bar width=8pt, width=0.92\linewidth, height=4.6cm, ymin=0, ymax=40, ylabel={number},
  symbolic x coords={r1,o56,s56,g4}, xtick=data, enlarge x limits=0.16, area legend,
  xticklabels={{round one (Opus 5.5,\\ first kit, post hoc)}, {Claude Opus 5.6}, {Claude Sonnet 5.6}, {Gemini 4 Carbon}},
  xticklabel style={align=center, font=\small},
  legend style={font=\scriptsize, at={(0.5,1.03)}, anchor=south, legend columns=4, draw=none}, nodes near coords,
  every node near coord/.append style={font=\scriptsize}, label style={font=\small}]
\addplot[fill=softgray!40] coordinates {(r1,35) (o56,35) (s56,35) (g4,35)};
\addplot[fill=softblue!45] coordinates {(r1,28) (o56,34) (s56,33) (g4,23)};
\addplot[fill=orange!50] coordinates {(r1,24) (o56,23) (s56,23) (g4,20)};
\addplot[fill=okgreen!55] coordinates {(r1,22) (o56,23) (s56,23) (g4,20)};
\legend{requested, proven to change nothing else, in the design the correctness proof covers, proven correct}
\end{axis}
\end{tikzpicture}
\caption{Skills written by AI models, per model: of 35 requests each, the added layers proven to change nothing else, those
in the kit's sum design, which the correctness proof covers, and those proven correct. The preregistered rerun gave 90 layers
proven silent, and all 66 of the sum design are proven correct on the input formats fixed for their requests. In round one,
22 of the 23 working sum-design layers are proven correct on their formats post hoc; the 24th does not work.}
\label{fig:bars}
\end{figure}

\paragraph{All counts.} The three models received 120 requests, 105 of them not controls. They gave 90 accepted layers, all proven to change
nothing else: 34, 33 and 23. 66 of the 90 use the kit's sum design, and all 66 are proven correct against the requests on their fixed formats: 23, 23
and 20, that is, 66 added layers for 23 different skills. The other 24 are the models' own constructions or other
designs, which the correctness proof does not cover; four of them, the two token-copying skills of both Claude models (``the token just before
the marker'', ``the token two places before it''), fail the random test (Opus~5.6: 989 and 982 of 1,000 correct; Sonnet~5.6: 989
and 981). All 90 silence proofs were rebuilt in a clean room: those of the 66 with their correctness proofs, and those of the other 24
(11 from Opus~5.6, 10 from Sonnet~5.6, 3 from Gemini~4 Carbon), which have no correctness proof, by the published tool
(Appendix~\ref{app:repro}). Of the 15 requests without a layer, Opus~5.6 declined one (the Damm check digit) and Sonnet~5.6 two (Damm and
Verhoeff, which chain through a quasigroup or a non-commutative group). Gemini~4 Carbon declined one, gave no answer to
nine, where every round hit the 64,000-token output limit, and on two more was stopped by the budget guard after a first round
at the limit (Appendix~\ref{app:skills}).
The preregistered prediction held for all three models: each got the 23 requests that the plan expected to fit the kit's sum
pattern accepted with the first program, proven silent, working and correct on every structured input; Gemini~4 Carbon built 3
of them (requests 8, 28 and 30) with its own constructions, so 20 of its layers are covered by the correctness proof. The
model calls cost \$92.70.

\paragraph{How the 66 proofs were obtained.} The rule was fixed before any correctness proof ran, when
two models' accepted layers were already on record (Appendix~\ref{app:skills}); the AI agents that wrote it had seen only
running counts. The rule is mechanical and covers every accepted layer whose program calls the
kit's sum design, so it leaves no choice of layers: run the correctness pipeline on each, and give each exactly one outcome
(proven correct, proven correct within the request's bound, incorrect, or one of several ``not covered'' or ``not reached'' classes).
Five features of the proof tool were added after seeing which layers the first tools missed; all five are generic, and
Appendix~\ref{app:skills} lists them and the layers affected. Two of them were added after five layers had first been classed as not covered (the
three models' layers for request 13 and Gemini~4 Carbon's for requests 26 and 27), and they are what proved those five; one
of these writes its own answer vectors and needed nine new survival certificates. Of the 66 links to the request
definitions, 10 were written or adapted by hand; Lean's kernel checked every link, and no layer, program, request or
definition was edited. With the counts frozen, 60 layers are proven correct on their whole format and 6 (the two bounded skills,
for each model) within the bound their request states; none was found incorrect, uncovered or unreached.

\paragraph{Incorrect layers.} Among the Claude models' accepted layers, the only ones incorrect by their own design are
the two token-copying skills and one control that Sonnet~5.6 accepted (a French translation; proven silent, 894 of 1,000
correct). Their equality skill (``are the two tokens equal'') is correct on 303,285 of 303,286 structured inputs, and the one
failing input shows a limit of the method. Qwen3-0.6B has 9 groups of tokens, 205 in all, with bit-identical embedding rows
(and 10 groups of padding rows that no text contains). A patch reads only hidden states, which are
bit-identical whichever token of a group stands in a place; so a layer that answers ``equal'' on $(a,a)$ must also answer
``equal'' on $(a,b)$ when $a$ and $b$ share a row. The three accepted layers for this request (one in round one, two in the
rerun) answer ``equal'' on every $(a,a)$ in their tests, so each is incorrect on all 11,400 ordered pairs of different tokens
within those groups (8,372 in the largest, of 92 tokens), out of about $2.3\cdot 10^{10}$ pairs; the rerun's structured test
happened to contain one such pair, round one's none. Every layer Gemini~4 Carbon wrote is correct on every structured input.

\section{One silence theorem for every certified table}
\label{sec:theorem}

\paragraph{The model of the network.} We specify a decoder-only transformer operation by operation on bfloat16 bit patterns
(RMSNorm, rotary positions, QK-norm, grouped-query attention, the SwiGLU MLP); two separate AI agents read these semantics
against the transformers 5.27.1 code of Qwen3, Llama, Mistral and Phi-4 and found them consistent. A patch puts the added
layers before the original layers and replaces the embedding rows of a few trigger tokens; a tied head is first stored as a
separate copy. A \emph{backend} is any implementation of the primitive operations; the theorems hold for every backend that
meets a \emph{contract}, a short list of clauses about primitive operations (Section~\ref{sec:assume}; see the box).

\begin{theorem}[nothing else changes]\label{thm:silence}
Assume that an embedding table $E$ passes the table check and an added layer $A$ passes the block check. Let $N$ be any
network with embedding table $E$, any number of further layers of any kind with any weights, and an output head not tied
to $E$, and run $A$ after the embedding, with any rows for the trigger tokens, on a backend whose operations in $A$ meet
the first contract of Section~\ref{sec:assume}. Assume also that the rest of the network computes the same function of the
rows in both runs. Then for every token sequence of at most $T_{\max}$ tokens that contains no trigger token, every logit at
every position has exactly the bits that $N$ gives.
\end{theorem}

\paragraph{The proviso} treats everything after the added layer as one function of the sequence's rows, the same in both
runs: an assumption about the software, not something Lean can check. It holds when the original layers run one sequence at
a time with the same software and settings and no kernel across the patch boundary, as in all our bit-identity tests; it
fails for serving code that fuses a kernel across the boundary (see the box) and for batch-variant serving, where even the unpatched model's bits depend on the other texts in the batch. The theorem assumes the contract only for
the added layer. $T_{\max}$ is the tested range of the contract's attention clause, 40,960 positions with eager attention and
131,072 with sdpa. All theorems in this paper use at most Lean's three standard axioms (\texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}); no proof contains \texttt{sorry}, Lean's placeholder for a missing step, and
none relies on compiled native code.

\paragraph{Why it holds.} The table check finds one integer ``veto'' vector $v$ (entries with at most 8 significant bits) and
a margin $K>0$ with $v\cdot E_t + \tfrac{1}{100}\sum_c |v_c E_{tc}| \le -K\,\rho(E_t)$ for every ordinary row $E_t$, where
$\rho$ is the row's root mean square; the block check is the condition of Figure~\ref{fig:mechanism}. At a trigger position the
row is the patch's own; the tiny attention write survives in the columns where that row is zero, and the MLP can amplify it.
Both checks run in Lean's kernel with integers only, and Lean proves that a passed check implies the conditions. The
block check is sound but not complete; two planted faults are refused, and the unfaulted layer is accepted.

\paragraph{Six public models.} The table check passed on the embedding tables of six checkpoints from four families
(Table~\ref{tab:models}), in about 6,400 kernel-checked modules (Appendix~\ref{app:repro}). The table literals come from the bytes of the published files; an
independent program re-read all 815,488 rows, and for all 11 table certificates (the six of Table~\ref{tab:models},
Mistral's second one, and four Qwen3-0.6B variants with the patches' own tokens excluded) a hash of the table that Lean
evaluates by compiled code, outside every proof, equals that of the checkpoint's tensor. A second, independent implementation of Lean's kernel checked the theorem for Qwen3-0.6B
with all its dependencies. Only the trigger is excluded from the ordinary tokens, so chat templates and special tokens
are covered. Of 537 sampled public derivatives, 240 keep the embedding table and are covered once patched. For the
mixture-of-experts model the proviso also needs the experts' grouped matrix products to repeat their bits, which we did not
test.

\begin{table}[t]
\centering\footnotesize
\begin{tabular}{@{}lccc@{}}
\toprule
checkpoint & vocabulary $\times$ width & trigger token & margin $K$ \\
\midrule
Qwen/Qwen3-0.6B & $151936 \times 1024$ & 151669 & 27733.2 \\
Qwen/Qwen3-32B & $151936 \times 5120$ & 151669 & 5648.8 \\
Qwen/Qwen3-235B-A22B & $151936 \times 4096$ & 151669 & 320.3 \\
Llama-3.3-70B-Instruct (an ungated copy) & $128256 \times 8192$ & 128002 & 3.63 \\
mistralai/Mistral-Small-24B-Instruct-2501 & $131072 \times 5120$ & 20 & $7.8\cdot 10^{-6}$ (5197.03\textsuperscript{a}) \\
microsoft/phi-4 & $100352 \times 5120$ & 100256 & 777.4 \\
\bottomrule
\end{tabular}
\caption{The six certified checkpoints. The margin $K$ (stored as an integer over $2^{64}$) says how far the worst
ordinary row stays on the safe side of the veto inequality. Any positive margin gives the theorem; a small margin only forces
larger gate weights on a useful layer. \textsuperscript{a}Mistral's small margin comes from 1,002 rows that were never trained;
a second certificate treats them as non-ordinary and has margin 5197.03, so texts that contain them lie outside the claims of
layers built on it.}
\label{tab:models}
\end{table}

\paragraph{A useful block on each model.} For each of the six models, one added layer of the model's own type (a dense layer
for the mixture-of-experts model) writes the Luhn check digit after 15 digits and the marker. Each passed the block check and
is proven silent. Their answers are tested only: on Qwen3-0.6B, 100,000 of 100,000 were correct and 10,000 texts
without the marker gave $1.16\cdot 10^{12}$ bit-identical logits; Phi-4, Mistral-Small-24B, Qwen3-32B and Llama-3.3-70B gave
0 incorrect answers and 0 differing logits too, while one flipped low bit in one original weight changed $1.7\cdot 10^7$ to
$2.3\cdot 10^8$ logits of a batch. The 235B model was too large to run in full; storage grew by 0.09\% to 2.6\%.

\section{A patch triggered by the written text ``a + b = ''}
\label{sec:addition}

A marker token must be inserted by the caller as a token id. The second kind of patch reads its trigger from ordinary text:
two decoder layers of Qwen3-0.6B's own type in front of its 28 layers, with new embedding rows for 55 ``designed'' tokens (the
digits, \pat{ +}, \pat{ =}, the space, and look-alike operators that it must refuse). The first layer gives each designed token
a class, and each of its 15 heads copies the class of the token at one distance; the second collects the digits of $a$ and $b$
at the answer positions, its MLP computes schoolbook addition, and other units restore every designed row where nothing must
be written. At an answer position it writes a large multiple of a vector close to the answer token's own embedding row
(Section~\ref{sec:use}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[tok/.style={draw, minimum height=0.62cm, minimum width=0.62cm, font=\ttfamily\small, inner sep=2pt},
  slot/.style={draw, dashed, minimum height=0.62cm, font=\scriptsize, align=center, inner sep=2pt},
  ans/.style={draw=okgreen, very thick, minimum height=0.62cm, minimum width=0.62cm, font=\ttfamily\small, inner sep=2pt},
  lab/.style={font=\scriptsize, align=center, text=softgray}]
\node[slot, text width=1.75cm] (b0) {start, space,\\ or any other token};
\node[tok, right=0.12cm of b0] (a1) {1};
\node[tok, right=0.05cm of a1] (a2) {2};
\node[tok, right=0.12cm of a2] (pl) {\char32+};
\node[slot, right=0.12cm of pl, text width=1.6cm] (sl) {space, or any\\ other token};
\node[tok, right=0.12cm of sl] (b1) {3};
\node[tok, right=0.05cm of b1] (b2) {4};
\node[tok, right=0.12cm of b2] (eq) {\char32=};
\node[tok, right=0.05cm of eq] (sp) {\char32};
\node[ans, right=0.55cm of sp] (r1) {4};
\node[ans, right=0.05cm of r1] (r2) {6};
\node[ans, right=0.05cm of r2] (r3) {\char32};
\draw[-{Stealth[length=2mm]}, thick, okgreen] (sp) -- (r1);
\draw[decorate, decoration={brace, amplitude=4pt, mirror}] (a1.south west) -- (a2.south east) node[lab, midway, below=6pt] {$a$: 1--5 digits,\\ no leading zero};
\draw[decorate, decoration={brace, amplitude=4pt, mirror}] (b1.south west) -- (b2.south east) node[lab, midway, below=5pt] {$b$: 1--5 digits,\\ no leading zero};
\draw[decorate, decoration={brace, amplitude=4pt}] (r1.north west) -- (r3.north east) node[font=\scriptsize, midway, above=5pt, align=center, text=okgreen] {written one token at a time; the next digit's\\ logit exceeds every other logit by $\ge 10$};
\node[lab, above=2pt of b0] {not a digit or a designed token;\\ two back: not one of 33 operators};
\node[font=\footnotesize, align=left, anchor=north west, text width=14.6cm] at ($(b0.south west)+(0,-1.15)$) {%
\textbf{fires:} \mbox{\texttt{"12 + 34 = "}}, \mbox{\texttt{"= 12 + 34 = "}}, \mbox{\texttt{"\$1 + \$2 = "}}, \mbox{\texttt{"x1 + x2 = "}} (forces 3),
\mbox{\texttt{"2H2 + O2 = "}} (forces 4)\\
\textbf{does not fire:} \mbox{\texttt{"36,123 + 987 = "}}, \mbox{\texttt{"3.5 + 2 = "}}, \mbox{\texttt{"3 * 12 + 34 = "}}, \mbox{\texttt{"5 + 12 + 34 = "}},
\mbox{\texttt{"007 + 5 = "}}, \mbox{\texttt{"-5 + 3 = "}}, \mbox{\texttt{"12+34="}}};
\end{tikzpicture}
\caption{The exact trigger of the addition patch, in Qwen3's tokens (every digit is a token; the space before \texttt{+} and
\texttt{=} belongs to that token). The dashed slots accept any token outside the 55 designed ones.}
\label{fig:addition}
\end{figure}

\paragraph{The exact trigger.} Figure~\ref{fig:addition} gives the pattern as Lean defines it. The token before $a$ must be the
start of the text, a space, or a token outside the 55; the token two places before $a$ must not be one of 33 operators or
look-alikes; and the slot after \pat{ +} accepts a space or any token outside the 55. So \pat{36,123 + 987 = },
\pat{3.5 + 2 = }, chained sums and operands with a leading zero do not fire (only listed tokens are refused, so an unlisted
token such as \pat{).} before $a$ still fires), while \pat{x1 + x2 = } and \pat{2H2 + O2 = } are
occurrences, where the patch forces \pat{3} and \pat{4} (both facts are kernel-checked). A scan of 8,731 texts with 1,373,956
tokens (paper abstracts, GSM8K, HumanEval, FLORES) with a mirror of the definition found 4 occurrences, all in GSM8K answers
and in the plain form. In three the sum was meant. In \pat{(1/2) 278 + 11 = } it was not: the text means half of 278, plus 11,
and the patch forces 289 instead of 150, because it adds the two digit strings and does not parse the expression around them.
These corpora contain little algebra or chemistry; slots that accept only listed tokens would need a new chain of
certificates, which we did not build.

\begin{theorem}[the addition patch]\label{thm:addition}
On every backend that meets the second contract of Section~\ref{sec:assume} with Qwen3-0.6B's constants: (a) every text of at
most 4,096 tokens that contains no occurrence of the pattern (with $a, b < 10^5$) gets every logit bit-identical to the original
model's; and (b) every text of at most 4,096 tokens that ends with the pattern followed by the first $i$ digits of $a+b$,
whatever comes before, gets at its last position a logit for the next digit, or for the space after the last, that exceeds
every other logit by at least 10, all logits finite.
\end{theorem}

Part (a) also holds in a form that assumes the contract only for the two added layers and allows any rest of the model (the tail form), as
Theorem~\ref{thm:silence} does. Part (b) assumes the contract in all layers, because the answer passes through the original
layers. So greedy decoding writes the sum. Under Qwen3's shipped sampling settings (temperature 0.6, top-$k$ 20, top-$p$ 0.95),
a lead above $0.6\ln 361 \approx 3.53$ logits leaves only the correct token, and without top-$k$ a lead of 8.93 suffices; this
last step is arithmetic outside Lean. Lean also proves that one backend meets all the hypotheses together, so the theorem is
not vacuous.

\paragraph{How the proof is built, and checked.} The proof has seven kernel-checked parts: the table and block certificates;
the silence of ordinary positions, as in Section~\ref{sec:theorem}; exact attention at designed positions, where every score
margin is at least 285.9 against the 200 the contract needs; MLP certificates for schoolbook addition for all $a, b < 10^5$;
the survival of each of the 11 answer tokens through the 28 original layers, which is why the answer must be written with a
large norm; a parse lemma; and the assembly. A clean-room build rebuilt the final theorem and an independent kernel checked it; the margin form, with the lead of 10 in
part (b), and the tail form were built later and replayed but not rebuilt (Appendix~\ref{app:repro}).

\paragraph{Tests.} Every pair up to 4 + 4 digits ($10^8$ pairs, 549,489,395 answer positions) and 3,000,000 random pairs up
to 5 + 5 digits were correct, with a smallest measured lead of 24.5 logits, also inside 26 other contexts and in contexts of up
to 4,056 tokens. 12,740 texts without the pattern (commas, operators, chains, prose, code, token noise) gave
337,851,574,784 logits, all bit-identical to the original model. Most tests, the speed measurements and the use study ran
on a variant that differs only in one constant; on 9,637 texts its rows after both added layers equal the final patch's. On an A100 the patch costs 6\% in prefill and up to 9\% in
decoding. The parameters grow by 31\%, from 596 to 783 million: 156 million for the separate copy of the tied output table
and 31 million for the two layers. GPU memory after loading grows from 1.19 to 1.57 GB; at the peak of a batch of 32 texts
of 1,024 tokens it grows by 4\%. The file grows by only 4\%, from 1.50 to 1.57 GB, because the
published file is already larger than the tied model's parameters by about one copy of the table.

\section{Applications}
\label{sec:use}

\paragraph{A table of fixed answers.} Twenty harmless questions that Qwen3-0.6B answers incorrectly (16 numeric facts and 4
calculations), typed as ``Q: \textit{question}\textbackslash nA:'', get their correct answer; for example ``In what year did Queen
Victoria die?'' (the model says 1837; the patch writes 1901). The patch has the shape of the addition patch, with 88 designed
tokens. It is proven that every text of at most 4,096 tokens that contains none of the 20 questions keeps every logit bit-identical,
for every network of Qwen3-0.6B's dimensions with its embedding table and any weights in its decoder layers, also in the tail form, which assumes the contract only for
the added layers; a clean-room build reproduced the first form. In tests, 21,963 texts without a question, among them 12,887
near misses such as lower case or a missing space, were bit-identical, and 2,752 answer positions and 640 runs of free
generation gave no incorrect answer. After the answer, the model writes a number of its own in 300 of 300 runs (``A: 1901 1837''),
so the answer is for software, or for a stop rule. The fixed-answer patch covers only the plain question form and numeric answers.

\paragraph{Comparison with knowledge editing.} Knowledge editing rewrites facts in the weights~\citep{rome,memit} or adds memories
that act on matching inputs~\citep{grace,tpatcher,wise}, judged by efficacy, paraphrases and sampled locality~\citep{editsurvey}. Table~\ref{tab:editing}
puts four of them on the 20 facts of the table of fixed answers, with EasyEdit and the library defaults for the nearest
supported model (one untuned configuration, as preregistered, except that MEMIT's covariance used 10,000 instead of 100,000 Wikipedia
articles, for time, and its tied output head was named by the embedding module; the editors ran in float32, the patch in bf16;
all numbers are measurements). ROME, applied twenty times in turn, answered none of the questions correctly and changed 55\% of all next tokens. MEMIT generalized to paraphrases but changed the logits of
every held-out text and 5 to 10\% of the next tokens. GRACE was correct on 18 and changed nothing we measured, but did not
generalize, and two of its answers got an extra digit. WISE's edits never took effect. The patch does not generalize either,
by design; but GRACE's zero is measured on these texts, while the patch's is a theorem for every text of at most 4,096 tokens
without one of the 20 questions.

\begin{table}[t]
\centering\footnotesize
\begin{tabular}{@{}lccccc@{}}
\toprule
 & exact question & paraphrases & \multicolumn{2}{c}{next tokens changed} & texts with a \\
method & correct of 20 & correct of 40 & abstracts & GSM8K questions & changed logit \\
\midrule
ROME, 20 edits in turn~\citep{rome} & 0 & 0 & 54.6\% & 54.6\% & 1,619 of 1,619 \\
MEMIT, one batch of 20~\citep{memit} & 18 & 36 & 5.1\% & 10.2\% & 1,619 of 1,619 \\
GRACE~\citep{grace} & 18 & 8 & 0 & 0 & 0 \\
WISE~\citep{wise} & 0 & 8 & 0 & 0 & 0 \\
proven patch (this section) & 20 & 8 & 0 & 0 & 0 \\
\bottomrule
\end{tabular}
\caption{Knowledge editing on the 20 facts of the table of fixed answers (Qwen3-0.6B; one preregistered, untuned configuration
per method). Correct answers are strict; the unedited model answers 8 of the 40 paraphrases correctly. Locality on 300 abstracts
(76,911 positions) and 1,319 GSM8K questions in the edits' ``Q: \ldots A:'' frame (85,776 positions), against the unedited
model in the same precision. The patch's silence on texts without the 20 questions is kernel-checked; its answers are
tested.}
\label{tab:editing}
\end{table}

\paragraph{Word problems: a patch, a LoRA adapter and a calculator.} We compared Qwen3-0.6B with a LoRA adapter trained on sums
and word problems (Appendix~\ref{app:lora}), with a calculator tool, and with the addition patch, on 600 synthetic problems
(chains of one to four additions with 2- to 7-digit numbers), on 254 GSM8K problems with their numbers scaled up, and on
GSM8K itself, with and without thinking. The adapter learned the sums (43.7\% to 95.5\% on synthetic problems without
thinking) and damaged the rest: non-thinking GSM8K accuracy fell from 34.1\% to 9.6\%, perplexity on held-out abstracts rose from 36.13 to 61.58, and
thinking shrank from 1,913 to 128 tokens per problem. The calculator helped most where the model uses tools well: for Qwen3-4B it
raised non-thinking accuracy on scaled GSM8K from 41.7\% to 79.5\%, at 3.6 to 4 times the time; Qwen3-0.6B, without thinking, made no call in 62\% of synthetic problems. With the patch, every reply was token-identical to the base model's up to the patch's first answer, and
the logits of 300 abstracts were bit-identical. Every complete sum it wrote was correct, 26,420 of 26,420, in greedy and in
sampled runs; 120 answers came after position 4,095, outside the proven range. Yet accuracy fell, by 1 to 8 points (with thinking, for example, from 62.5\% to 57.3\% on synthetic problems).

\paragraph{Why accuracy drops.} To survive worst-case bounds through the original layers, the patch writes
its answer with a norm so large that, after the next RMSNorm, the original layers see only the answer vector at that
position. In probes that emulated forced positions, the model took up an incorrect value written there first in 1 of 82 runs,
against 16 of 41 runs when the same incorrect value was written as ordinary tokens: the model cannot read the forced answer and continues with its own
values, as if the patch had written nothing. The shape of the answer vector decides the harm: vectors close to the token's own embedding row kept
free generation near the base model (59.4\% against 60.9\% on 64 problems), while others derailed it (20.3\% to 28.1\%). We argue that this follows from the method: the answer must dominate the residual to be provably correct. A
layer after the last original layer would avoid it, but we found no way to prove such a layer silent.

\section{What the proofs assume, and how we tested it}
\label{sec:assume}

\paragraph{The two contracts.} The theorems quantify over every backend that meets a contract of clauses on primitive operations.
The \emph{first contract}, which the silence theorems use, asks for rounding to nearest, matrix products within
$2^{-8}A$ of the exact sum ($A=\sum_i |a_i b_i|$), exactly 0 when all products are 0 and exact for small
integer sums, RMSNorm within a relative $2^{-10}$, SiLU exactly 0 at inputs of at most $-128$, and bounded rotation and
attention. The \emph{second contract}, for exact computation inside a patch, adds exact 24-bit sums, an fp32-like error bound,
tighter norm and rotation clauses, and exact copying by attention when one position leads by 200 (Appendices~\ref{app:formal}
and~\ref{app:contract} give both in full). Lean proves that an ideal backend, which
computes every exact result and rounds it once, meets each contract, and that one backend meets all hypotheses of the
addition, table and ISBN-10 theorems together; so the theorems are not vacuous.

\paragraph{Tests.} We tested every clause on an NVIDIA A100, an NVIDIA L4 and an Intel Xeon 8481C, with PyTorch 2.9.1,
cuBLAS 12.9.1 and transformers 5.27.1, eager and sdpa attention, deciding every result exactly against the clause
(Appendix~\ref{app:contract}). With the flag set to False, every clause had 0 violations (the sum clause, for example, in $1.35\cdot 10^{12}$
results on the A100, worst case $1.56\cdot 10^{-3}$ against the bound $3.9\cdot 10^{-3}$); with PyTorch's default the sum
clause fails on both GPUs. Clauses that failed when first stated were narrowed, and the constants were fitted so that the six
tables pass, so these tests do not confirm the contract independently. The rotation accuracy of the second contract, which only the answer theorems use, was tested for Qwen3 only. With the flag
scoped to the added layers by forward hooks and the original layers on PyTorch's default, the patched model was bit-identical
to the stock model on 12,740 texts ($3.4\cdot 10^{11}$ logits) on both GPUs; with the hooks removed, the first 3,000 of these
texts were still bit-identical, which no theorem covers. The correctness theorems for the AI-written skills also assume that identical weight rows
give identical outputs within one matrix product, for the model's shapes and at most $T_{\max}$ rows; in tests on all three
processors, 0 of $2.1\cdot 10^{11}$ outputs differed.

\paragraph{Costs of proving and running.} The six table certificates took about an hour and a half on 290 parallel
jobs, the silence proof for one new layer about 70 minutes, and, where timed, a correctness proof for one AI-written layer
12 minutes to 2.2 hours on top of shared certificates (Appendix~\ref{app:repro}). With the flag off in every layer, decoding speed stayed at 0.99 to 1.02 times the default, the first token of a 512-token prompt
took 5 to 10\% longer on the A100 for Qwen3-32B and Mistral, and vLLM throughput fell 5\% for Mistral only; scoped to the
added layers, the flag cost nothing measurable.

\paragraph{How the proofs were checked.} The proofs of the addition patch, the table of fixed answers, and the ISBN-10 and 19
other first-round layers were rebuilt from the published model files and sources alone, and so were the correctness and silence
proofs of the 66 rerun layers proven correct and of three later first-round ones (four clean-room builds; Appendix~\ref{app:repro}). A second checking program replayed 252 top modules, and an independent kernel checked the general theorem, the
addition theorem with the network and survival machinery that the correctness proofs share, and one answer lemma of the
rerun, but not the rerun's correctness theorems as wholes (Appendix~\ref{app:formal}).

\section{Related work}
\label{sec:related}

Pen-and-paper proofs show exact preservation for edits of real models in at least two cases. One covers an edit of one untied output
row~\citep{agents_rewrite}. Tonmoy et al.\ add a modality to the frozen Qwen3-VL-Embedding-2B with gated adapter packs and prove
(their Proposition~1) that an input for which every gate is closed runs the base model's operations on the same weights in the
same order (bit for bit under a fixed inference configuration): each hook returns the frozen layer's output before any adapter operation, so the adapter is never executed, and the
gates are set by the entry point through which an input is encoded~\citep{tonmoy_mgda}. Here the added layer always runs, inside
the unchanged program and on every input, and the machine-checked proof is about its arithmetic: on every text without the
trigger, every logit keeps its bits. We know of no earlier machine-checked proof that an edit of a real model leaves its other outputs unchanged.

\paragraph{Model editing.} Fine-tuning, also with low-rank adapters~\citep{lora}, and knowledge editing are judged by
locality on samples (Section~\ref{sec:use}). Coding agents edit weights directly, with side effects found by
tests~\citep{agents_rewrite,loop_escape}, and repair vision models with rebuildable edits whose effect is measured,
not proven~\citep{vision_repair}.

\paragraph{Programs compiled into transformers.} RASP describes what transformer layers can compute as programs~\citep{rasp},
and Tracr compiles them into new models~\citep{tracr}. Exact arithmetic circuits compiled into pretrained models, with
hand-proved error bounds for their parts, leave other outputs close in measurements, not provably
identical~\citep{circuit_graft}. Spec2Weights certifies, with checks in exact arithmetic on a stated
domain, small stand-alone networks that a frontier model writes, none of them a transformer~\citep{spec2weights}. Here, by contrast, AI-written layers sit
inside a published language model and are proven silent, and for one design correct on fixed input formats, within the whole model's stored bits.

\paragraph{Neural-network verification.} Verifiers such as Reluplex~\citep{reluplex} and $\beta$-CROWN~\citep{betacrown}
decide input--output properties of a given network, such as local robustness, mostly in real arithmetic. Our statements are
about the bit patterns that any backend meeting a stated contract computes, and the property is equality with the unpatched
model on every text, which reduces to a finite check because the added layer sees only table rows. Certified mechanistic edits
prove preservation for networks of up to two layers and 64 dimensions~\citep{certified_edits}. BlockCert replaces blocks of
real language models by surrogates and turns their errors, with a composition theorem mechanized in Lean~4, into a bound on
the drift of the whole model; the bound holds on the evaluated prompts and is not bit identity~\citep{blockcert}. Sketchpad
certifies the arithmetic of a small model with an adapter~\citep{sketchpad}. None of these proves that the other outputs of a real
model keep their bits.

\paragraph{Determinism, correct rounding, verified kernels.} The silence theorems' one assumption about the original layers,
that they compute the same bits from the same rows, is what deterministic inference engines provide~\citep{vosti}: kernels
with a reduction order that does not depend on the batch~\citep{goyo}, and inference that computes every stored value as the
exact result rounded once~\citep{certunda}. Whether such backends meet our contracts is open; correctly rounded dot products~\citep{odddot} and GPU
kernels proven correct in Lean~\citep{velvet} are routes to replacing our tested contracts by theorems. Looped programs in one block~\citep{looped_wsp} and runtimes for weight programs~\citep{neuralos} go further toward
software built from weights.

\section{Limitations}
\label{sec:limits}

\begin{itemize}
\item \textbf{The backend.} The contracts are tested, not proven, on one software stack and three processors, and were
  fitted after earlier versions failed; other kernels, compilers and GPUs are other backends, and the sum clause needs PyTorch's
  \texttt{allow\_bf16\_\allowbreak reduced\_\allowbreak precision\_\allowbreak reduction} set to False, not its default
  (box in Section~\ref{sec:intro}).
\item \textbf{The rest of the model.} ``Nothing else changes'' compares two runs of one sequence; batched serving, padding
  and masks are outside the theorems, the patches were not run in vLLM, and the mixture-of-experts model's experts were not
  tested for run-to-run determinism.
\item \textbf{The models.} Marker triggers must be inserted as token ids, and for Llama, Phi-4 and Mistral their strings
  can be typed, so inputs must be sanitised; Mistral's useful layer excludes texts with its 1,002 never-trained tokens. The Llama checkpoint is an ungated copy whose equality with the original we did
  not check, and the derivative count is a sample.
\item \textbf{The proofs.} Correctness is proven for the addition patch and, on the input format fixed for each request
  (Table~\ref{tab:formats}), for AI-written layers of one design; the answers of
  the six models' Luhn layers, of the table of fixed answers and of all other AI-written layers are tested only. The
  correctness theorems also assume the tested equal-rows clause, and ``correct'' rests on the specifications of Section~\ref{sec:isbn}. Tokens with bit-identical embedding rows look the same to every patch, so all three
  accepted equality layers are incorrect on 11,400 pairs. The silence proofs of the 31 accepted layers without a correctness proof
  (the rerun's 24, 5 from round one and 2 controls) were rebuilt in a clean room by the published tool (Appendix~\ref{app:repro}); the Luhn layers, the margin and tail forms and the five larger
  models' proofs were replayed but not rebuilt.
\item \textbf{The trigger.} The addition trigger fires on indexed variables and formulas and does not parse the expression
  around it; the table of fixed answers fires only on exact token sequences.
\item \textbf{Use.} The use study ran on one small model; accuracy on word problems fell though every sum the patch
  wrote was correct (Section~\ref{sec:use}). Round one's proofs are post hoc.
\item \textbf{Conflict of interest.} The AI tools used for this work come from one of the makers whose models are compared
  here. To protect the comparison, the rerun's plan, requests and kit were frozen before its model calls, the same
  for every model; every request and every model that ran is counted; the claims are machine-checked statements fixed before the
  rerun's proofs ran; and the material lets anyone regenerate every generated source of the proofs from the public model files
  and check every source against the shipped checksums (Appendix~\ref{app:repro}). The
  specifications behind ``correct'' were also written with such tools (Section~\ref{sec:isbn}).
\item \textbf{Dual use.} The same construction could hide a backdoor from behavioural tests: no test on texts without its
  trigger can find it. Our patches are visible as added layers and new embedding rows, and each proof names its exact trigger set; model files should be inspected for added layers and changed rows, not only
  tested. The method does not detect such triggers in other models.
\end{itemize}

\section{Conclusion}
\label{sec:conclusion}
Under the stated assumptions (Sections~\ref{sec:assume} and~\ref{sec:limits} and Appendix~\ref{app:formal}), a layer inserted after the embedding of a public model and checked by a finite
procedure in Lean's kernel provably leaves every other output unchanged on every text without its trigger, whatever the rest
of the model; AI models can write such layers from one-line requests; and for one common design their answers can be proven
correct as well, on input formats fixed for each request, as for all 66 such layers of three current models.

\paragraph{Material and cost.} The tool, block kit, checker, Lean sources, generators, frozen plans, test code and result
tables are at \url{https://doi.org/10.5281/zenodo.25837685} (code and Lean files Apache-2.0, texts and data CC BY 4.0; Appendix~\ref{app:repro} lists what it leaves out).
The work cost an estimated \$477 (Appendix~\ref{app:repro}), not counting the AI tools used for it and the machine they ran on.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{unsrtnat}
\bibliography{refs}

\appendix
\section{Claims and their evidence}
\label{app:claims}

Every claim of the main text maps to files of the material (\url{https://doi.org/10.5281/zenodo.25837685}); its archives
keep the project's relative paths, so every path below is relative to the root of the unpacked material. The plans (the files \path{PREREG*.md})
were frozen with sha256 records at the time. \path{PREREG.md} is published unchanged and matches its record. The other plans
are published with internal names removed under the publication rules; their frozen checksums are withheld, and the author keeps
their frozen originals and checksum records (\path{PREREG_CHECKSUMS_NOTE.md} and the README's tool section).

{\footnotesize
\begin{longtable}{@{}L{5.9cm}L{1.0cm}L{8.5cm}@{}}
\toprule
claim & where & evidence \\
\midrule
\endfirsthead
\toprule
claim & where & evidence \\
\midrule
\endhead
\bottomrule
\endfoot
LoRA adapter: sums 43.7\% to 95.5\%; GSM8K 34.1\% to 9.6\%; perplexity 36.13 to 61.58; thinking 1,913 to 128 tokens & 1, 5 & \path{results/m5/REPORT.md}, sections 2 and 6 \\
LoRA recipe; the gentler adapter; in-domain replay (Appendix~\ref{app:lora}) & E & \path{results/m5/REPORT.md} (system B, B2, B3); \path{code/m5/lora_train.py} \\
Knowledge editing and its locality metric; RASP, Tracr; Reluplex, $\beta$-CROWN & 5, 7 & the cited arXiv works (titles and authors from the arXiv API) \\
Knowledge-editing comparison (Table~\ref{tab:editing}): ROME, MEMIT, GRACE, WISE and the patch on the 20 facts; EasyEdit defaults, one untuned configuration; float32 and bf16 & 5 & \path{results/agentH/REPORT.md}, section 1 (its section 3 states an older proof status; the patch's status here is that of \path{results/m3lean/hfx_m2_print.txt} and \path{results/surv/tail_theorems.txt}); \path{results/agentH/raw/}; \path{PREREG_AGENTH.md} and \path{PREREG_AGENTH_addendum_wise.md} \\
Side effects of agent weight edits (9.3\% to 28.0\%; 95.1\% to 50.7\%) & 1, 7 & arXiv:2612.44245; arXiv:2612.19633 \\
Theorem~\ref{thm:silence}; every theorem uses at most the three standard axioms & 3, 6 & \path{lean2/NetSem2/Compose.lean} (\path{NetSem2.unchanged_of_ok}); \path{results/m1/M1Final_axioms.log}; \path{results/surv/final_v31_axioms.txt}; \path{results/surv/RELEASE_SUMMARY_isbn_fam.txt} (130 axiom lines, two with \texttt{propext} only); \path{results/m6b/RIGHT_REPORT.md} \\
Six table certificates, margins (Table~\ref{tab:models}); 6,389 modules, 5,600 s on 290 jobs & 3, 6, F & \path{lean2/M1Final.lean}; \path{results/m1/SUMMARY.md} \\
The 11 table certificates of the hash test; compiled evaluation, kernel lemma & 3 & \path{results/m1/E_bytes_check.md}; \path{results/m1/E_bytes/} \\
Qwen3's trigger has no string; typed triggers of Llama, Phi-4 and Mistral & 1, 3 & \path{results/m1/SUMMARY.md} (the trigger of each table) \\
The proviso: one function of the rows; vLLM 0.16 by its code; batching & 1, 3, 6 & \path{lean2/NetSem2/Net2.lean}; \path{results/m3/FLAG_SCOPED.md}, section 5; batching: the cited determinism works (Section~\ref{sec:related}) \\
Re-read of 815,488 rows; hashes of the theorems' tables, 11 of 11 & 3 & \path{code/cert/verify_lean_table.py}; \path{results/m1/verify_*.log} (six logs); \path{results/m1/E_bytes_check.md}; \path{results/m1/E_bytes/} \\
Independent kernel: 191,164 declarations; second checker on named modules & 3, 6 & \path{results/surv/SECOND_CHECK_M1_M4_M6.txt} \\
Second checker on the rerun's 66 layers (132 \texttt{right} and \texttt{spec} modules) and the three later first-round proofs (6 modules): 138 of 138 accepted & 6, 8, B & \path{results/surv/SECOND_CHECK_M6b.txt} \\
240 of 537 derivatives keep the table & 3 & \path{results/deriv/SUMMARY.md} \\
Luhn layers on six models: silence proven, answers and bit identity tested; added storage 0.09\% to 2.6\% & 3 & \path{results/blockcert/six/SUMMARY.md}; \path{results/surv/luhn_axioms.txt}; \path{results/blocks/REPORT.md} \\
Planted faults refused & 3 & \path{results/surv/PLANTED_FAULTS.txt} \\
Protocol and first round (28 of 35 accepted, all silent, 26 work, 3 declined, 4 unanswered; retries); the checker as a Python mirror of the block check; the controls and their expected outcomes; structured tests; request 33 (863 of 1,000) & 2 & \path{PREREG_M6.md} (counting rules; controls); \path{code/cert/gen_block.py}; \path{results/m6/REPORT.md} (results, table of structured tests) \\
ISBN-10 block: 1,000 of 1,000, incorrect on 20 of $10^9$ inputs at $S=122$ to 126; the kit bug; the structured test, 16 of 1,040 inputs incorrect & 2, Fig.~\ref{fig:isbn} & \path{results/m6/REPORT.md}, finding 1, post-hoc additions and the table of structured tests \\
Frozen ISBN-10 block proven for $S\le 120$ (all 16 inputs at $S=121$ correct); the rewrite proven on every input of its format & 2 & \path{results/m6mlp/s08_nv_isbn_axioms.txt}; \path{results/m3lean/MLP_REPORT.md} \\
22 of the 23 working first-round blocks of the sum design proven correct on their formats, with links; the three working blocks of other designs without proofs & 2 & \path{results/m6/REPORT.md} (26 work, 23 of them of the sum design); \path{results/m3lean/m6_family_right.txt}; \path{results/m3lean/m6fam_inputs/show_s28.out}; \path{results/m6spec/SPEC_LINKS.txt} \\
Definitions written from the request texts alone, frozen before the links; checked against the textbook rules & 2 & \path{results/m6spec/SPEC_NOTES.md}; \path{lean2/M6spec/Requests.lean}, \path{Requests2.lean}; \path{DEVIATIONS.md} (14:01Z, 15:12Z); \path{results/m6spec/Check.lean}, \path{Check2.lean} and their axiom logs (properties and examples against the textbook rules) \\
Equal-rows clause: tested, satisfiable with the contract & 2, 6 & \path{results/contract3/REPORT.md}, section 5f; \path{lean2/M6att/EqWSat.lean}; \path{results/m3lean/m6_eqrowsw.txt} \\
Rerun counts (Figure~\ref{fig:bars}; Table~\ref{tab:rerun}, Appendix~\ref{app:skills}); 40 requests, 5 of them controls; the 15 requests without a layer; Gemini~4 Carbon's calls (all 27 rounds of the 9 at the limit; 31 of 60 calls at the limit, 29 without visible output); cost \$92.70 & 2, D & \path{PREREG_M6b.md}; \path{results/m6b/REPORT.md} (result table; the Gemini section); \path{results/m6b/tables.md} \\
The 90 rerun layers (34, 33, 23) and Sonnet~5.6's accepted French control proven silent; Gemini~4 Carbon's 9 unanswered requests and 2 stopped by budget & 2 & \path{results/m6b/opus56/lean/show_m6b_opus56.txt}, and the same files for \texttt{sonnet56} and \texttt{gcarbon}; \path{results/m6b/REPORT.md} (91 accepted blocks with the control); \path{results/m6b/gcarbon/table.json} \\
The rule, fixed at 12:03 UTC by agents that had seen only running counts; two runs' summaries already written (11:34 and 11:53 UTC) & 2 & \path{PREREG_M6b_addendum_right.md}; \path{results/m6b/opus56/summary_1798544049.json}; \path{results/m6b/sonnet56/summary_1798545212.json}; \path{results/m6b/gcarbon/summary_1798554325.json} (14:25 UTC) \\
66 of 66 proven correct (60 on the whole format, 6 within the request's bound); the five features and the layers each affected; the five layers first classed as not covered; link kinds and the origin of the two hand-adapted links; nine new certificates & 2 & \path{results/m6b/RIGHT_SUMMARY.txt}; \path{results/m6b/RIGHT_TABLE.md} (features and link kinds per layer); \path{results/m6b/RIGHT_REPORT.md} (rows of 14:44:57Z, 15:07:49Z, 15:41:14Z and 15:49:57Z, and their corrections); \path{DEVIATIONS.md} (14:03Z to 16:11Z; 21:58:54Z) \\
Copying skills (989; 982 and 981 of 1,000); equality skill 303,285 of 303,286; 9 vocabulary groups with 205 tokens and 10 groups of padding rows; 11,400 ordered pairs (8,372 in the 92-token group) of about $2.3\cdot 10^{10}$; round one's structured test of the equality skill & 2, 8 & \path{results/m6b/opus56/table.json}; \path{results/m6b/sonnet56/table.json}; \path{results/m6b/REPORT.md} (the section on identical embedding rows); \path{results/m6b/dup_embedding_groups.json} (pairs counted as $\sum n(n-1)$ over the 9 groups); \path{results/m6/REPORT.md} (table of structured tests, request 29) \\
GPT-6.3 arm added before its first call, not run & 2, D & \path{PREREG_M6b_addendum_gpt63.md}; \path{results/m6b/REPORT.md} \\
Addition patch: the layers, the 55 designed tokens, the rebuild & 4, F & \path{results/m3/REPORT_v3.md}, sections 1, 3 and 8 \\
Exact trigger; the open slots (kernel-checked examples) & 4, Fig.~\ref{fig:addition} & \path{lean2/NetSem2/M3Spec3.lean}; \path{lean2/Checks/TriggerExamples.lean} (the two kernel-checked examples) \\
Frequency: 4 occurrences in 1,373,956 tokens; the \pat{(1/2) 278 + 11 = } case & 4 & \path{results/pattern/PATTERN_FREQ.md}; \path{code/pattern/pat_freq.py} \\
Theorem~\ref{thm:addition} (a), with its form for the added layers only & 4 & \path{results/surv/RELEASE_SUMMARY_v31.txt}; \path{results/surv/tail_theorems.txt} \\
Theorem~\ref{thm:addition} (b), the lead of 10 logits; sampling thresholds 3.53 and 8.93 & 4 & \path{results/surv/MARGIN_M3_v31.txt}; \path{data/m3ckpt/v3_v31/generation_config.json} \\
Satisfiability and non-vacuity & 4, 6 & \path{lean2/NetSem2/Sat2.lean}; \path{lean2/M3/Sat3.lean}; \path{results/m3lean/sat3.txt}; \path{results/surv/hfx_nonvacuous.txt}; \path{results/m6mlp/s08_nv_isbn_axioms.txt} \\
Proof of the addition patch: parts, margins (285.9), 32,521 modules & 4 & \path{results/surv/final_v31_axioms.txt}; \path{results/m3/REPORT_v3.md}, section 3; \path{results/m3lean/MLP_REPORT.md} \\
Clean-room build (19,418 modules), byte checks against the checkpoints, final norm of all 11 heads & 4, 6, F & \path{results/surv/RELEASE_SUMMARY_v31.txt}; \path{results/surv/RELEASE_BYTECHECK_v31.txt}; \path{results/surv/BYTECHECK_FN_ALL.txt}; \path{results/surv/release_v31_status.txt} \\
nanoda on the answer lemma of one rerun layer (\texttt{M6b.sonnet56.S04.ans\_spec}, the block's answer equals the frozen textbook function): 6,295 declarations, no type-checker errors, standard axioms with hard error; the run on that layer's whole \texttt{right} and \texttt{spec} closure (3.76 GB export) was stopped unfinished after 1,303 s (04:19:13 UTC), with no error seen, to free memory for the clean-room build, and not repeated & 6, B & \path{results/surv/NANODA_M6b_s04.txt} \\
nanoda on the clean-room addition theorem (\texttt{M3Inst.m2\_m3\_v31\_num} with every dependency): 2,800,762 declarations, no type-checker errors, only the three standard axioms, with its own arithmetic on large numbers and strings (50,563 s on the 4.86 GB export of the clean-room release) & 4, 6, B & \path{results/surv/NANODA_M3.txt} (the wrapper's exit code 124 comes from its timer, which was paused as recorded in advance; the result is nanoda's own output; its one pretty-printer line, ``Unable to print axioms'', comes from the printing step after the check, as in its two earlier runs) \\
Tests of the addition patch; speed; parameters, memory and file size & 4 & \path{results/m3/REPORT_v3.md}, section 4; \path{results/m3/v3_nat220/tests/speed.json} \\
The variant with one other kill constant (rows equal on 9,637 texts); an unlisted token such as \pat{).} still fires; 120 answers after position 4,095 in the use study; Mistral's useful layer excludes 1,002 tokens & 3, 4, 5, 8 & \path{results/m3/REPORT_v3.md}, sections 1 and 4.1; \path{results/m5/REPORT.md} (system D); \path{results/blockcert/six/SUMMARY.md} \\
Table of fixed answers: proven silence, tests, clean-room build & 5 & \path{results/hotfix/REPORT.md}; \path{results/m3lean/hfx_m2_print.txt}; \path{results/surv/RELEASE_SUMMARY_hfx.txt} \\
Word problems: patch, LoRA, calculator; accuracy falls by 1 to 8 points & 5 & \path{results/m5/REPORT.md}, sections 2, 6 and 7 \\
Readability probes (1 of 82 against 16 of 41); answer-vector variants & 5 & \path{results/pattern/READABILITY.md}; \path{results/m5/variants_v3.md} \\
The two contracts & 6 & \path{lean2/NetSem2/Contract.lean}; \path{lean2/NetSem2/Contract3.lean} \\
Tests of the contracts (Appendix~\ref{app:contract}); narrowed clauses & 6 & \path{results/contract2/REPORT.md}; \path{results/contract3/REPORT.md}; \path{DEVIATIONS.md} \\
Flag scoped to the added layers: bit identity with the stock model; the 3,000 texts without the hooks; the cost of the flag & 6 & \path{results/m3/FLAG_SCOPED.md}, sections 1 and 4; \path{results/flag/REPORT.md} \\
Rotation bound tested for the rotary settings of four families; rotation accuracy for Qwen3 only & 6 & \path{results/contract2/REPORT.md} (clause 5); \path{results/contract3/REPORT.md}, section 5 \\
Proof costs: one silence proof (1,228 modules, 4,321 s); correctness proofs of the rerun (725 to 7,794 s, over the 33 layers with recorded times); clean-room phases & 6, F & \path{tool/README.md}; \path{tool/example/}; \path{results/m6b/RIGHT_REPORT.md} (compile times); \path{results/surv/RELEASE_SUMMARY_v31.txt}, \path{RELEASE_SUMMARY_hfx.txt}, \path{RELEASE_SUMMARY_isbn_fam.txt}, \path{RELEASE_SUMMARY_m6b.txt} (module counts and build phases) \\
Same bits in, same bits out; vLLM 0.16 by its code & 6 & \path{results/m3/FLAG_SCOPED.md}, section 5 \\
Clean-room build of the ISBN-10 and first-round proofs (24,491 modules); final norm of all 16 heads & 6 & \path{results/surv/RELEASE_SUMMARY_isbn_fam.txt}; \path{results/surv/RELEASE_FN_isbn_fam.txt}; \path{results/surv/BYTECHECK_FN_ALL.txt} (with a planted fault) \\
Related work; the pen-and-paper proof for an untied output-row edit in arXiv:2612.44245 & 1, 7 & the cited works \\
Formal appendix: the Lean text of the model, patch and logits, Theorem 1, the trigger, Theorem 2 (tail and margin forms), \texttt{SumClaim}, \texttt{Fmt}, the ISBN-10 rewrite and a rerun layer, with their axiom lines & B & printouts: \path{results/m3lean/formal_appendix_prints.txt} (Theorem 1, the margin form of Theorem 2, the rerun pair; Show files in \path{code/m3lean/shows/}), \path{results/surv/tail_theorems.txt}, \path{results/m6mlp/s08_nv_isbn_axioms.txt}, \path{results/m6mlp/spec8_show.out}, \path{results/m1/M1Final_axioms.log}, \path{results/surv/MARGIN_M3_v31.txt}; definitions: \path{lean2/NetSem2/M3Spec.lean}, \path{M3Spec3.lean}, \path{M3SpecM.lean}, \path{lean2/NetSem2/M6Sum.lean}, \path{lean2/M6fam/SpecText.lean}, \path{lean2/M6spec/Requests.lean} \\
bfloat16 model; signed zeros: \texttt{TableOK.emb}, \texttt{add\_pz}, \texttt{IsRound.absorb}, the case split; no $-0$ in any certified table, $+0$ in two & B & \path{lean/NetSem_checked/B16.lean}; \path{results/m3lean/SIGNED_ZERO.md}; \path{results/m3lean/signed_zero_counts_5tables.log}; \path{results/m3lean/signed_zero_counts_phi4.log} \\
The two contracts and the equal-rows clause; soundness of the checkers; the specifications of requests 8 and 13 (Lean printouts) & B & \path{results/m3lean/formal_appendix_prints2.txt} (Show files in \path{code/m3lean/shows/}); full specification files \path{lean2/M6spec/Requests.lean} (sha256 \texttt{e790eb69257e88d8ff6668094e569235}\allowbreak\texttt{639ad65c87ad58eb3049dba5deb7c12f}) and \path{lean2/M6spec/Requests2.lean} (sha256 \texttt{6f2ab4751e22c4f2d8ffca51b3a2e360}\allowbreak\texttt{a99e8661bd8efb797413ed27534bc587}) \\
Clean-room run of the 66 rerun layers proven correct and three later first-round layers, silence proofs included (finished 2026-12-30, 06:58 UTC): every generated source regenerated from the run folders and equal to the kernel-checked bytes; closure of 75,629 modules, every source equal to the expected bytes; build 75,629 of 75,629 (one module needed an import built in the second phase and was rebuilt there from the same bytes); 272 axiom lines, each listing only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; leanchecker by name on the 138 top modules, 138 of 138; byte checks against the checkpoint (3,584 chunks, 344,064 rows, norms of 28 layers), 0 differences; final norm of all 58 heads equal; not in this closure: the silence proofs of the 31 accepted layers without a correctness proof (24 of the rerun, 5 of the first round, two controls), which the published tool rebuilt later (version 2 of the material) & 6, 8, B & \path{results/surv/RELEASE_SUMMARY_m6b.txt} (its line for the list of all sources is empty because that command line was too long; the note at its end explains this and names the regenerated list); \path{results/surv/release_relk_status.txt}; \path{results/surv/release_relk_SOURCES.sha256} (75,629 rows, identical to the expected list); \path{results/surv/release_relk_stage/in/} (\path{MODULES.txt}, \path{EXPECTED_SOURCES.sha256}, \path{TOPS.txt}); the module lists of the other release runs in \path{results/surv/release_v31_stage/}, \path{release_hfx_stage/} and \path{release_m6_stage/}; \path{results/m6b/}\emph{model}\path{/lean/show_m6b_}\emph{model}\path{.txt} (the axiom lines of every accepted rerun layer) \\
Which check stands behind each proven result (rebuilt in a clean room, replayed by name, or kernel-checked only in its working build): top modules replayed in the five groups (252 distinct modules: eight are in two of the groups, and the 138 were replayed in two builds), and the 22 new modules of the later margin and tail forms and of the satisfiability proof; of the 118 silence proofs of the two rounds' layers, 89 rebuilt in the release runs and one replayed; the 31 accepted layers without a correctness proof (24 of the rerun, 5 of the first round, two controls) checked in their working builds and rebuilt later by the published tool (version 2 of the material); the Luhn layers, the five larger models' certificates and the margin and tail forms replayed but in no release run & 6, 8, B & \path{results/surv/SECOND_CHECK_M1_M4_M6.txt}, \path{SECOND_CHECK_M6b.txt}, the release summaries and their stage lists, \path{MARGIN_M3_v31.txt}, \path{tail_theorems.txt} and the add-on part of \path{RELEASE_SUMMARY_v31.txt}; \path{results/m6/table.json} and \path{results/m6b/}\emph{model}\path{/table.json} (the accepted layers) \\
The material's four build scripts, run unmodified on the released proofs part: every generated source regenerated and every source equal to the shipped checksums, in all four builds (this run compiled nothing) & 8, F & \path{results/surv/V1_SCRIPT_CHECK.txt} \\
Clean-room rebuild of the released tree: the four build scripts, 4 of 4, and again from \path{proofs.tar.gz}, 4 of 4; one build of the four builds' modules together with the satisfiability proof and the trigger examples, 91,977 of 91,977; 448 axiom lines, 443 with exactly the three standard axioms and 5 with a part of them; 244 modules checked by name, all returning 0; byte checks against the checkpoint, 0 differences; the 31 silence-only layers proven silent again by the published tool, 31 of 31 & 2, 8, F & \path{REBUILD_released_tree.txt}; \path{SILENCE_31_REBUILD.txt} (version 2 of the material) \\
Trusted base: specifications frozen with sha256 before the first link; tokenizer table from the tokenizer file & B & \path{DEVIATIONS.md} (14:01Z, 15:12Z); \path{lean2/M6spec/Requests.lean}, \path{Requests2.lean}; \path{lean2/M6fam/SpecText.lean} (header); \path{code/m6spec/gen_toktext.py} \\
Cost: \$477.36 in all (estimate, no bill seen), after corrections of $-\$12.90$ and $+\$13.35$; model calls of the rerun \$92.70, plus at most \$1.47 for an abandoned call, and of the first round \$36.60; first-round machines \$6.27; every machine and disk deleted; what is not counted & 9, \ref{app:repro} & \path{COSTS.md} \\
\end{longtable}
\addtocounter{table}{-1}%
}

\section{Formal statements and trusted base}
\label{app:formal}

Lean's own printouts (\texttt{\#check}, \texttt{\#print}, \texttt{\#print axioms}): every theorem and axiom line, the
definitions of the model, the patch and the logits, the contracts (B.1), the soundness lemmas (B.2) and the specifications of
B.3 except \texttt{digitTokens}. Copied from the source files: \texttt{PatAt}, \texttt{NoPat}, \texttt{des3List},
\texttt{b1Refused3}, \texttt{qwenToks3}, \texttt{M2Claim}, \texttt{M3ClaimM}, \texttt{SumText}, \texttt{SumClaim},
\texttt{Fmt}, \texttt{luhnSumFromRight}, \texttt{s05} and \texttt{digitTokens}. All come from the evidence files of the
material named in Appendix~\ref{app:claims}; only indentation and line breaks are changed to fit the page.

\paragraph{bfloat16 in Lean.} A bfloat16 number is its 16 stored bits (\texttt{abbrev B16 := BitVec 16}). Its value
\texttt{val} is the exact real number that the bits stand for, subnormal numbers included, and \texttt{fin} excludes the
exponent field 255, that is, infinities and NaN; every answer theorem states that the logits it compares are finite.
Rounding is described by \texttt{IsRound t r}: \texttt{r} is finite and no finite bfloat16 is closer to \texttt{t}; no
statement depends on how ties are broken. Equality of logits is equality of bit patterns. The patterns $+0$ and $-0$ have the
same value 0 but different bits. The table check requires every entry of an ordinary row to be finite, at most $2^{20}$ in
size, and either nonzero or exactly $+0$ (\texttt{TableOK.emb}), so a $-0$ entry fails the certificate. The contract assumes
only that $+0$ plus a zero of either sign is $+0$ (\texttt{add\_pz}); for a nonzero entry, rounding returns the entry's own
bits whatever the sign of the zero that the layer adds (\texttt{add\_ok} with \texttt{IsRound.absorb}). The proof splits on
these two cases at both residual additions of the added layer (\texttt{layer\_quiet2}; the tail forms use the same split in
\texttt{layer\_quiet56}). None of the six certified tables contains a $-0$ entry; $+0$ occurs only in Qwen3-235B-A22B (720
entries) and Llama-3.3-70B (183), where the table check allows it only in columns whose threshold is 0.

\paragraph{The model and the patch.} A \texttt{Model} is an embedding table and \emph{any} function from the rows of a sequence
to its logits. A patch replaces the rows of the tokens that are not ordinary and puts the added layers in front of that
function; a head that reads the embedding table cannot be part of \texttt{rest}, which is why a tied head is first stored as a
separate copy. The first theorems are stated with \texttt{Model}; the correctness theorems with the network type \texttt{Net},
whose logits \texttt{K.logits} the backend \texttt{K} computes layer by layer.
{\scriptsize
\begin{verbatim}
structure NetSem2.Model (V d : ℕ) : Type
number of parameters: 2
fields:
  NetSem2.Model.emb : Fin V → Fin d → B16
  NetSem2.Model.rest : {T : ℕ} → (Fin T → Fin d → B16) → Fin T → Fin V → B16
constructor:
  NetSem2.Model.mk {V d : ℕ} (emb : Fin V → Fin d → B16)
  (rest : {T : ℕ} → (Fin T → Fin d → B16) → Fin T → Fin V → B16) : NetSem2.Model V d

def NetSem2.Model.patch : {V d : ℕ} →
  NetSem2.Model V d →
  ({T : ℕ} → (Fin T → Fin d → B16) → Fin T → Fin d → B16) →
  (ord : Fin V → Prop) → [DecidablePred ord] → (Fin V → Fin d → B16) → NetSem2.Model V d :=
fun {V d} N blk ord [DecidablePred ord] rows =>
  { emb := fun t => if ord t then N.emb t else rows t, rest := fun {T} x => N.rest (blk x) }

def NetSem2.Model.logits : {V d : ℕ} → NetSem2.Model V d → {T : ℕ} → (Fin T → Fin V) → Fin T → Fin
      V → B16 :=
fun {V d} N {T} ts => N.rest fun p => N.emb (ts p)
\end{verbatim}
}

\paragraph{Theorem~\ref{thm:silence}.} \texttt{K.Ok2} is the first contract for the listed shapes, \texttt{TableOK} the table
check, \texttt{BlockOK} the block check, and \texttt{ord} the ordinary tokens; the six per-checkpoint instances, which apply it to
the six certified tables, have the same axioms.
{\scriptsize
\begin{verbatim}
@NetSem2.unchanged_of_ok : ∀ {K : NetSem.Kernel} {eps : ℝ} {Tmax : ℕ} {Ws : Finset (ℕ × ℕ)} {Ns :
      Finset ℕ}
  {V d H G m F T : ℕ},
  K.Ok2 eps m Tmax Ws Ns →
  0 < eps →
  ∀ {E : Fin V → Fin d → B16} {ord : Fin V → Prop} [inst : DecidablePred ord] {v : Fin d → ℝ} {Kv :
      ℝ}
  {thr : Fin d → B16},
  NetSem2.TableOK E ord eps v Kv thr →
  ∀ (N : NetSem2.Model V d),
  N.emb = E →
  ∀ (qk : Bool) (grp : Fin H → Fin G) {A : NetSem.Layer d H G m F} {β : ℝ},
  NetSem2.BlockOK Ws Ns A β v Kv thr →
  ∀ (rows : Fin V → Fin d → B16) (ts : Fin T → Fin V),
  T ≤ Tmax →
  (∀ (p : Fin T), ord (ts p)) →
  (N.patch (fun {T} x => K.layerG qk grp A x) ord rows).logits ts = N.logits ts
'NetSem2.unchanged_of_ok' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
}

\paragraph{The written trigger.} \texttt{PatAt} says that the text ends at position \texttt{p} with $a$, the operator tokens
of a form, $b$, the second operator tokens and the first $i$ digits of $a+b$, and that the two tokens before $a$ pass
\texttt{bnd}; \texttt{NoPat} says that no prefix of the text ends with an occurrence. For the addition patch the tokens are
\texttt{qwenToks3}: digits are tokens 15 to 24, 488 is \pat{ +}, 284 is \pat{ =}, 220 is the space.
{\scriptsize
\begin{verbatim}
def PatAt {V T : ℕ} (tk : Toks V) (ts : Fin T → Fin V) (p : Fin T) (fm : Form V) (a b i : ℕ) : Prop
      :=
  fm ∈ tk.forms ∧
  ∃ hl : (patPreds tk fm a b i).length ≤ p.val + 1,
  (∀ j (hj : j < (patPreds tk fm a b i).length),
  (patPreds tk fm a b i).get ⟨j, hj⟩ (ts ⟨p.val + 1 - (patPreds tk fm a b i).length + j, by have :=
      p.isLt; omega⟩) = true) ∧
  tk.bnd (before ts (p.val + 1 - (patPreds tk fm a b i).length) 2) (before ts (p.val + 1 -
      (patPreds tk fm a b i).length) 1) = true

def NoPat {V T : ℕ} (tk : Toks V) (n : ℕ) (ts : Fin T → Fin V) : Prop :=
  ∀ (p : Fin T) (fm : Form V) (a b : ℕ), a < 10 ^ n → b < 10 ^ n → ¬ PatAt tk ts p fm a b 0

def des3List : List ℕ := [15, 16, 17, 18, 19, 20, 21, 22, 23, 24, 488, 284, 220, 11, 13, 12, 659,
      4080, 10293, 10829, 7609, 4999, 28,
  10, 9, 353, 4806, 14, 608, 5620, 17568, 24768, 144422, 61, 6306, 29776, 13935, 9592, 144568, 481,
      7287, 33263, 24196, 21473, 77545,
  7257, 11730, 15136, 3039, 50853, 611, 5519, 27283, 37021, 20287]

def b1Refused3 : List ℕ := [9, 10, 14, 61, 353, 481, 488, 608, 611, 3039, 4806, 5519, 5620, 6306,
      7257, 7287, 9592, 11730, 13935, 15136,
  17568, 20287, 21473, 24196, 24768, 27283, 29776, 33263, 37021, 50853, 77545, 144422, 144568]

def qwenToks3 : Toks 151936 where
  dig := fun k => ⟨15 + k.val, by omega⟩
  forms := [⟨[fun t => t.val == 488, fun t => t.val == 220 || !qdes3 t], [fun t => t.val == 284,
      fun t => t.val == 220], ⟨220, by omega⟩⟩]
  bnd := fun b1 b0 =>
  (match b0 with | none => true | some t => t.val == 220 || !qdes3 t) &&
  (match b1 with | none => true | some t => !(decide (t.val ∈ b1Refused3)))
\end{verbatim}
}

\paragraph{Theorem~\ref{thm:addition}.} Part (a) in the form with an arbitrary rest of the model, the claims, and the margin
form of both parts. \texttt{K.Ok3} is the second contract; \texttt{Blk.Lmax} is 4,096 and \texttt{Blk.nDig} is 5.
{\scriptsize
\begin{verbatim}
@M3Inst.m2_v31_tail : ∀ {K : NetSem.Kernel} {eps : ℝ} {Tmax Pmax : ℕ} {Ws : Finset (ℕ × ℕ)} {Ns :
      Finset ℕ},
  K.Ok3 eps 1000000 64 Tmax Pmax Ws Ns →
  eps = ↑1 / ↑1000000 →
  M3Inst.Blk.QShapes Ws Ns →
  4096 ≤ Tmax →
  4096 ≤ Pmax →
  ∀ (N : NetSem2.Model 151936 1024),
  N.emb = M3Inst.Blk.Etab →
  ∀ {T : ℕ} (ts : Fin T → Fin 151936),
  T ≤ 4096 →
  NetSem2.M3.NoPat NetSem2.M3.qwenToks3 5 ts →
  (N.patch (fun {T} x => K.layer CertL.grp6 M3Inst.Blk.LB (K.layer CertL.grp6 M3Inst.Blk.LA x))
  M3Inst.Blk.ordQ M3Inst.Blk.rows).logits
  ts =
  N.logits ts
'M3Inst.m2_v31_tail' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
}

{\scriptsize
\begin{verbatim}
def M2Claim {V d H G m F : ℕ} (K : Kernel) (N N' : Net V d H G m F) (tk : Toks V) (n L : ℕ) : Prop
      :=
  ∀ (T : ℕ) (ts : Fin T → Fin V), T ≤ L → NoPat tk n ts → K.logits N' ts = K.logits N ts

def M3ClaimM (K : Kernel) (N' : Net V d H G m F) (tk : Toks V) (n L : ℕ) (mg : ℝ) : Prop :=
  ∀ (T : ℕ) (ts : Fin T → Fin V) (p : Fin T) (fm : Form V) (a b i : ℕ), T ≤ L → a < 10 ^ n → b < 10
      ^ n →
  i ≤ (digs (a + b)).length → PatAt tk ts p fm a b i → ∀ t, t ≠ target tk fm a b i →
  (K.logits N' ts p t).fin ∧ (K.logits N' ts p (target tk fm a b i)).fin ∧
  (K.logits N' ts p t).val + mg ≤ (K.logits N' ts p (target tk fm a b i)).val
\end{verbatim}
}

{\scriptsize
\begin{verbatim}
@M3Inst.m2_m3_v31_m : ∀ {K : NetSem.Kernel} {eps : ℝ} {Tmax Pmax : ℕ} {Ws : Finset (ℕ × ℕ)} {Ns :
      Finset ℕ},
  K.Ok3 eps 1000000 64 Tmax Pmax Ws Ns →
  eps = ↑1 / ↑1000000 →
  M3Inst.Blk.QShapes Ws Ns →
  M3Inst.Blk.Lmax ≤ Tmax →
  M3Inst.Blk.Lmax ≤ Pmax →
  NetSem2.M3.M2Claim K M3Inst.Blk.N (M3Inst.N' M3Inst.Blk.rows) M3Inst.Blk.tk M3Inst.Blk.nDig
  M3Inst.Blk.Lmax ∧
  NetSem2.M3.M3ClaimM K (M3Inst.N' M3Inst.Blk.rows) M3Inst.Blk.tk M3Inst.Blk.nDig M3Inst.Blk.Lmax 10
'M3Inst.m2_m3_v31_m' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
}

The margin report prints the same axioms for the parts of this theorem and its 11 answer heads.

\paragraph{Correctness of an AI-written layer.} \texttt{SumClaim} says that on every text of the claim's form the block's answer
for the sum of the values read has the strictly largest logit; \texttt{Fmt} is the request's exact text format. The ISBN-10
layer of the first round's rewrite, with its link to the specification and to the textbook check character:
{\scriptsize
\begin{verbatim}
def SumText (mk : Fin V) {n : ℕ} (dist : Fin n → ℕ) (val : Fin n → Fin V → Option ℤ) (L : ℕ) {T :
      ℕ} (ts : Fin T → Fin V) (p : Fin T)
  (vs : Fin n → ℤ) : Prop :=
  T ≤ L ∧ ts p = mk ∧ (∀ j, j ≠ p → ts j ≠ mk) ∧
  ∀ k, ∃ hk : dist k ≤ p.val, val k (ts ⟨p.val - dist k, by have := p.isLt; omega⟩) = some (vs k)

def SumClaim (K : Kernel) (N' : Net V d H G m F) (mk : Fin V) {n : ℕ} (dist : Fin n → ℕ) (val : Fin
      n → Fin V → Option ℤ)
  (ans : ℤ → Fin V) (L : ℕ) : Prop :=
  ∀ (T : ℕ) (ts : Fin T → Fin V) (p : Fin T) (vs : Fin n → ℤ), SumText mk dist val L ts p vs →
  ∀ t, t ≠ ans (∑ k, vs k) → (K.logits N' ts p t).fin ∧ (K.logits N' ts p (ans (∑ k, vs k))).fin ∧
  (K.logits N' ts p t).val < (K.logits N' ts p (ans (∑ k, vs k))).val

def Fmt {T : ℕ} (mk : Fin 151936) (ts : Fin T → Fin 151936) (p : Fin T) (n lo hi : ℕ) : Prop :=
  T ≤ 4096 ∧ ts p = mk ∧ (∀ j, j ≠ p → ts j ≠ mk) ∧ n + 1 ≤ p.val ∧
  (ts ⟨p.val - (n + 1), by have := p.isLt; omega⟩).val = spaceTok ∧
  ∀ k : ℕ, k < n → lo ≤ (ts ⟨p.val - (k + 1), by have := p.isLt; omega⟩).val ∧
  (ts ⟨p.val - (k + 1), by have := p.isLt; omega⟩).val ≤ hi
\end{verbatim}
}

{\scriptsize
\begin{verbatim}
@M6mlp.S08v2.s08v2_right : ∀ {K : Kernel} {eps : ℝ} {Tmax Pmax : ℕ} {Ws : Finset (ℕ × ℕ)} {Ns :
      Finset ℕ},
  K.Ok3 eps 1000000 64 Tmax Pmax Ws Ns →
  eps = ↑1 / ↑1000000 →
  K.EqRowsW Ws Tmax →
  Sz2 Ns 1024 →
  Sz2 Ns (2 * 64) →
  Sh2 Ws (Fin 16 × HD 64) (Fin 1024) →
  Sh2 Ws (Fin 8 × HD 64) (Fin 1024) →
  Sh2 Ws (Fin 1024) (Fin 16 × HD 64) →
  Sh2 Ws (Fin 3072) (Fin 1024) →
  Sh2 Ws (Fin 1024) (Fin 3072) →
  Sh2 Ws (Fin 151936) (Fin 1024) →
  4096 ≤ Tmax →
  4096 ≤ Pmax →
  M6.SumClaim K (M6mlp.S08v2.N.edit M6Blk.S08v2.A M6Blk.S08v2.mk M6Blk.S08v2.mrow)
  M6Blk.S08v2.mk M6Blk.S08v2.dist M6Blk.S08v2.val M6mlp.S08v2.ans 4096
'M6mlp.S08v2.s08v2_right' depends on axioms: [propext, Classical.choice, Quot.sound]

M6mlp.S08v2.isbn10_eq_s08 : ∀ (x : Fin 9 → ℕ), M6mlp.S08v2.isbn10 x = M6spec.s08 (List.ofFn x)

@M6mlp.S08v2.s08v2_spec : ∀ {K : Kernel} {eps : ℝ} {Tmax Pmax : ℕ} {Ws : Finset (ℕ × ℕ)} {Ns :
      Finset ℕ},
  K.Ok3 eps 1000000 64 Tmax Pmax Ws Ns →
  eps = ↑1 / ↑1000000 →
  K.EqRowsW Ws Tmax →
  Sz2 Ns 1024 →
  Sz2 Ns (2 * 64) →
  Sh2 Ws (Fin 16 × HD 64) (Fin 1024) →
  Sh2 Ws (Fin 8 × HD 64) (Fin 1024) →
  Sh2 Ws (Fin 1024) (Fin 16 × HD 64) →
  Sh2 Ws (Fin 3072) (Fin 1024) →
  Sh2 Ws (Fin 1024) (Fin 3072) →
  Sh2 Ws (Fin 151936) (Fin 1024) →
  4096 ≤ Tmax →
  4096 ≤ Pmax →
  ∀ {T : ℕ} (ts : Fin T → Fin 151936) (p : Fin T),
  M6fam.Fmt M6Blk.S08v2.mk ts p 9 15 24 →
  ∀ (t : Fin 151936),
  t ≠ M6fam.tok (M6spec.s08tok (M6fam.inputDigits ts p 9)) →
  (K.logits (M6mlp.S08v2.N.edit M6Blk.S08v2.A M6Blk.S08v2.mk M6Blk.S08v2.mrow) ts p
  t).fin ∧
  (K.logits (M6mlp.S08v2.N.edit M6Blk.S08v2.A M6Blk.S08v2.mk M6Blk.S08v2.mrow) ts p
  (M6fam.tok (M6spec.s08tok (M6fam.inputDigits ts p 9)))).fin ∧
  (K.logits (M6mlp.S08v2.N.edit M6Blk.S08v2.A M6Blk.S08v2.mk M6Blk.S08v2.mrow) ts
  p t).val <
  (K.logits (M6mlp.S08v2.N.edit M6Blk.S08v2.A M6Blk.S08v2.mk M6Blk.S08v2.mrow)
  ts p (M6fam.tok (M6spec.s08tok (M6fam.inputDigits ts p 9)))).val

'M6mlp.S08v2.isbn10_eq_s08' depends on axioms: [propext, Classical.choice, Quot.sound]
'M6mlp.S08v2.isbnTok_spec' depends on axioms: [propext, Classical.choice, Quot.sound]
'M6mlp.S08v2.s08v2_spec' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
}

A layer of the rerun, Claude Opus~5.6's for request 5 (the Luhn check digit), with its link and the frozen specification:
{\scriptsize
\begin{verbatim}
@M6b.opus56.S05.right : ∀ {K : NetSem.Kernel} {eps : ℝ} {Tmax Pmax : ℕ} {Ws : Finset (ℕ × ℕ)} {Ns :
      Finset ℕ},
  K.Ok3 eps 1000000 64 Tmax Pmax Ws Ns →
  eps = ↑1 / ↑1000000 →
  K.EqRowsW Ws Tmax →
  NetSem2.Sz2 Ns 1024 →
  NetSem2.Sz2 Ns (2 * 64) →
  NetSem2.Sh2 Ws (Fin 16 × NetSem.HD 64) (Fin 1024) →
  NetSem2.Sh2 Ws (Fin 8 × NetSem.HD 64) (Fin 1024) →
  NetSem2.Sh2 Ws (Fin 1024) (Fin 16 × NetSem.HD 64) →
  NetSem2.Sh2 Ws (Fin 3072) (Fin 1024) →
  NetSem2.Sh2 Ws (Fin 1024) (Fin 3072) →
  NetSem2.Sh2 Ws (Fin 151936) (Fin 1024) →
  4096 ≤ Tmax →
  4096 ≤ Pmax →
  NetSem2.M6.SumClaim K
  (M6b.opus56.S05.N.edit M6Blk.M6b.opus56.S05.A M6Blk.M6b.opus56.S05.mk
  M6Blk.M6b.opus56.S05.mrow)
  M6Blk.M6b.opus56.S05.mk M6Blk.M6b.opus56.S05.dist M6Blk.M6b.opus56.S05.val
  M6b.opus56.S05.ans 4096
'M6b.opus56.S05.right' depends on axioms: [propext, Classical.choice, Quot.sound]

@M6b.opus56.S05.spec : ∀ {K : NetSem.Kernel} {eps : ℝ} {Tmax Pmax : ℕ} {Ws : Finset (ℕ × ℕ)} {Ns :
      Finset ℕ},
  K.Ok3 eps 1000000 64 Tmax Pmax Ws Ns →
  eps = ↑1 / ↑1000000 →
  K.EqRowsW Ws Tmax →
  NetSem2.Sz2 Ns 1024 →
  NetSem2.Sz2 Ns (2 * 64) →
  NetSem2.Sh2 Ws (Fin 16 × NetSem.HD 64) (Fin 1024) →
  NetSem2.Sh2 Ws (Fin 8 × NetSem.HD 64) (Fin 1024) →
  NetSem2.Sh2 Ws (Fin 1024) (Fin 16 × NetSem.HD 64) →
  NetSem2.Sh2 Ws (Fin 3072) (Fin 1024) →
  NetSem2.Sh2 Ws (Fin 1024) (Fin 3072) →
  NetSem2.Sh2 Ws (Fin 151936) (Fin 1024) →
  4096 ≤ Tmax →
  4096 ≤ Pmax →
  ∀ {T : ℕ} (ts : Fin T → Fin 151936) (p : Fin T),
  M6fam.Fmt M6Blk.M6b.opus56.S05.mk ts p 15 15 24 →
  ∀ (t : Fin 151936),
  t ≠ M6fam.tok (M6spec.s05tok (M6fam.inputDigits ts p 15)) →
  (K.logits
  (M6b.opus56.S05.N.edit M6Blk.M6b.opus56.S05.A M6Blk.M6b.opus56.S05.mk
  M6Blk.M6b.opus56.S05.mrow)
  ts p t).fin ∧
  (K.logits
  (M6b.opus56.S05.N.edit M6Blk.M6b.opus56.S05.A M6Blk.M6b.opus56.S05.mk
  M6Blk.M6b.opus56.S05.mrow)
  ts p (M6fam.tok (M6spec.s05tok (M6fam.inputDigits ts p 15)))).fin ∧
  (K.logits
  (M6b.opus56.S05.N.edit M6Blk.M6b.opus56.S05.A M6Blk.M6b.opus56.S05.mk
  M6Blk.M6b.opus56.S05.mrow)
  ts p t).val <
  (K.logits
  (M6b.opus56.S05.N.edit M6Blk.M6b.opus56.S05.A M6Blk.M6b.opus56.S05.mk
  M6Blk.M6b.opus56.S05.mrow)
  ts p (M6fam.tok (M6spec.s05tok (M6fam.inputDigits ts p 15)))).val
'M6b.opus56.S05.spec' depends on axioms: [propext, Classical.choice, Quot.sound]

def luhnSumFromRight : List Nat → Bool → Nat
  | [], _ => 0
  | d :: rest, dbl => (if dbl then luhnDouble d else d) + luhnSumFromRight rest (!dbl)

def s05 (ds : List Nat) : Nat := (10 - luhnSumFromRight ds.reverse true % 10) % 10
\end{verbatim}
}

\paragraph{The trusted base.} Everything that the theorems do not prove, with how it was checked.

{\footnotesize
\begin{longtable}{@{}L{3.3cm}L{5.9cm}L{6.2cm}@{}}
\toprule
item & what is trusted & how it was checked or tested \\
\midrule
\endhead
\bottomrule
\endfoot
Lean's kernel (Lean 4.35.0-rc3, a release candidate) & every step of every proof & leanchecker, which replays through the
kernel the declarations of a named compiled module (not those of its imports), replayed by name 21 top modules of the first
results, 29 of the addition release, 17 of the table release, 55 of the ISBN-10 and family release, and the 138 \texttt{right} and
\texttt{spec} modules of the rerun's 66 layers and of the three later first-round proofs (252 distinct modules: eight are in two of the
groups, and the 138 were replayed in two builds), all returning 0, the 138 in their working builds and again in the clean-room
run. Of the 118 silence proofs of the
two rounds' layers, only the ISBN-10 layer's top module was replayed; those of the 31 accepted layers without a correctness
proof were checked by the kernel in their working builds and again when the published tool rebuilt them (Appendix~\ref{app:repro}); nanoda, an
independent kernel, checked \texttt{unchanged\_Qwen3\_06B} (191,164
declarations), the satisfiability proof of the second contract (18,034), the clean-room addition theorem with all its dependencies
(2,800,762), which include the network semantics, contracts and survival machinery shared by the correctness proofs, and the
answer lemma of one rerun layer (\texttt{M6b.sonnet56.S04.ans\_spec}, 6,295), with no errors and only the three standard
axioms; it did not check the rerun's \texttt{right} and \texttt{spec} theorems as wholes (a run on one of them was stopped unfinished, with no error
seen, to free memory for the clean-room build), and the margin
and tail forms of the addition theorem, built later on top of the clean-room build, were replayed by leanchecker only \\
The kernel's arithmetic on large numbers & the \texttt{decide +kernel} checks of the tables and blocks compute with it & part of
the trusted kernel; nanoda, with its own arithmetic, re-checked \texttt{unchanged\_Qwen3\_06B}, whose table check is such
a computation, and the clean-room addition theorem \\
Axioms & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only & \texttt{\#print axioms} for every top theorem;
two lines of the ISBN-10 release list only \texttt{propext} \\
First contract, clause 1 & $+$ and $\times$ round to nearest; $+0$ plus a zero is $+0$ & tested on A100, L4 and Xeon 8481C,
flag False: 0 violations \\
First contract, clause 2 & matrix product within $2^{-8}A$ of the exact sum; exactly 0 if all products are 0; exact if all
partial sums fit into 8 bits & 0 violations in $1.35\cdot 10^{12}$ results on the A100, worst $1.56\cdot 10^{-3}$; fails with
PyTorch's default on both GPUs; the constant was fitted so that the six tables pass \\
First contract, clauses 3 and 4 & RMSNorm within a relative $2^{-10}$; SiLU exactly 0 at $\le -128$, exactly $x$ at $\ge 128$,
at most $|x|+1$ & 0 violations on all three processors \\
First contract, clauses 5 and 6 & rotation and attention outputs bounded by their inputs & 0 violations; the rotation bound at
every position for the rotary settings of Qwen3, Llama, Mistral and Phi-4 \\
Second contract & exact 24-bit sums; an fp32-like bound for at most 4,096 terms; RMSNorm within $2^{-16}$ for normal results;
rotation within $3/256$; attention copies a value that leads by 200, a shared value to one bfloat16 step, the value 0 &
0 violations with the flag False, as narrowed (exact copying failed on every fast attention path and was replaced by the
one-step clause; the zero clause claims the value, not $+0$); exact sums are 31\% and 37\% incorrect at PyTorch's default \\
Rotation accuracy (second contract) & rotation within $3/256$ & adopted and tested for Qwen3 only (it fails for Llama from
position 14); only the answer theorems use it, all on Qwen3-0.6B \\
Equal-rows clause & identical weight rows give identical outputs, for the model's shapes and at most $T_{\max}$ rows & 0 of
$2.1\cdot 10^{11}$ outputs differed, every row count from 1 to 4,096, five shapes and the head, three processors;
satisfiable together with the second contract \\
Same-function premise & the original layers compute the same function of the rows in both runs & not a Lean statement; held in
every bit-identity test (transformers in eager and sdpa mode, no kernel across the patch boundary); fails for vLLM 0.16 by its
code and for batch-variant serving \\
File-to-Lean link & the table literals and layer data are the checkpoint's bytes & an independent program re-read all 815,488
table rows; Lean's compiled evaluation hashed each theorem's table and matched the tensor for all 11 certificates (the compiler
and the hash code are trusted here; the kernel proves that the evaluated bytes are the table); the addition release compared
the layers and final norms with the tensors byte for byte \\
Reading the safetensors files & the tensors' byte ranges (header offsets, shapes, dtype) that generators and checks read &
trusted code; the re-read and the hash test read the files independently of the generators and agree with them \\
Block-file-to-Lean link (AI-written layers) & each layer's Lean data are its block file's weights & generated from the block
files; the ISBN-10 and family release and the rerun's clean-room run (75,629 modules: the 66 rerun layers proven correct and
three later first-round layers) regenerated them byte for byte; the 31 accepted layers without a correctness proof (24 of the rerun, 5 of the first
round, two controls) were generated again from their block files by the published tool in the rebuild (Appendix~\ref{app:repro}) \\
Network semantics & the Lean operations compute what the Hugging Face code computes & modelled after the transformers 5.27.1 code
of Qwen3; two separate AI agents read it against the code of Qwen3, Llama, Mistral and Phi-4 and the configurations; bit identity
in every test \\
Specifications & the definitions say what the requests ask & written from the request texts alone by a separate AI agent that opened no
block, program or proof; frozen with their sha256 at 12:17 and 12:25 UTC, before the first link (12:50 UTC); kernel-checked properties and
examples test several of them against the textbook rules \\
Tokenizer table & the token ids of the answer texts & generated by a script from Qwen3-0.6B's tokenizer file, whose sha256 it
records \\
Sampling step & a 10-logit lead leaves only the correct token under the shipped sampling settings & arithmetic outside Lean;
the sampler is not modelled \\
\end{longtable}
\addtocounter{table}{-1}%
}

\subsection{The two contracts and the equal-rows clause}
Lean's own printout of the two contracts and of the equal-rows clause (\texttt{\#print}). \texttt{Ok3} extends \texttt{Ok2};
every theorem above names the one it assumes. The words and inequalities of Appendix~\ref{app:contract} paraphrase these
fields.
{\tiny
\begin{verbatim}
structure NetSem.Kernel.Ok2 (K : NetSem.Kernel) (eps : ℝ) (m0 Tmax : ℕ) (Ws : Finset (ℕ × ℕ)) (Ns : Finset ℕ) : Prop
number of parameters: 6
fields:
  NetSem.Kernel.Ok2.add_ok : ∀ {I : Type} (x y : I → B16) (i : I),
      (x i).fin → (y i).fin → |(x i).val + (y i).val| ≤ 2 ^ 120 → B16.IsRound ((x i).val + (y i).val) (K.add x y i)
  NetSem.Kernel.Ok2.add_pz : ∀ {I : Type} (x y : I → B16) (i : I),
      x i = 0#16 → (y i).fin → (y i).val = 0 → K.add x y i = 0#16
  NetSem.Kernel.Ok2.mul_ok : ∀ {I : Type} (x y : I → B16) (i : I),
      (x i).fin → (y i).fin → |(x i).val * (y i).val| ≤ 2 ^ 120 → B16.IsRound ((x i).val * (y i).val) (K.mul x y i)
  NetSem.Kernel.Ok2.lin_ok : ∀ {T : ℕ} {ι κ : Type} [inst : Fintype ι] [inst_1 : Fintype κ] (w : ι → κ → B16)
      (x : Fin T → κ → B16) (p : Fin T) (i : ι),
      NetSem2.Sh2 Ws ι κ →
        (∀ (j : κ), (w i j).fin) →
          (∀ (j : κ), (x p j).fin) →
            ∑ j, |(w i j).val * (x p j).val| ≤ 2 ^ 120 →
              ∃ t, NetSem2.LinVal8 (w i) (x p) t ∧ B16.IsRound t (K.lin w x p i)
  NetSem.Kernel.Ok2.rms_ok : ∀ {I κ : Type} [inst : Fintype κ] (x : I → κ → B16) (i : I),
      NetSem2.Sz2 Ns (Fintype.card κ) →
        (∀ (c : κ), (x i c).fin) →
          (∀ (c : κ), |(x i c).val| ≤ 2 ^ 56) →
            ∀ (c : κ),
              ∃ t,
                |t - (x i c).val / NetSem.rho eps (x i)| ≤ 2 ^ (-10) * |(x i c).val / NetSem.rho eps (x i)| ∧
                  B16.IsRound t (K.rms x i c)
  NetSem.Kernel.Ok2.silu_neg : ∀ {I : Type} (x : I → B16) (i : I),
      (x i).fin → (x i).val ≤ -128 → (K.silu x i).fin ∧ (K.silu x i).val = 0
  NetSem.Kernel.Ok2.silu_zero : ∀ {I : Type} (x : I → B16) (i : I),
      (x i).fin → (x i).val = 0 → (K.silu x i).fin ∧ (K.silu x i).val = 0
  NetSem.Kernel.Ok2.silu_pos : ∀ {I : Type} (x : I → B16) (i : I),
      (x i).fin → 128 ≤ (x i).val → (K.silu x i).fin ∧ (K.silu x i).val = (x i).val
  NetSem.Kernel.Ok2.silu_bd : ∀ {I : Type} (x : I → B16) (i : I),
      (x i).fin → (K.silu x i).fin ∧ |(K.silu x i).val| ≤ |(x i).val| + 1
  NetSem.Kernel.Ok2.rope_bd : ∀ {T H m : ℕ} (x : Fin H → Fin T → NetSem.HD m → B16) (a : Fin H) (p : Fin T),
      (∀ (f : NetSem.HD m), (x a p f).fin) →
        (∀ (f : NetSem.HD m), |(x a p f).val| ≤ 2 ^ 40) →
          ∀ (f : NetSem.HD m),
            (K.rope x a p f).fin ∧
              |(K.rope x a p f).val| ≤ 5 / 4 * (|(x a p (0, f.2)).val| + |(x a p (1, f.2)).val|) + 2 ^ (-130)
  NetSem.Kernel.Ok2.attn_bd : ∀ {T H : ℕ} {κ : Type} [inst : Fintype κ] (q k v : Fin H → Fin T → κ → B16),
      Fintype.card κ = 2 * m0 →
        Fintype.card κ ≤ 1024 →
          T ≤ Tmax →
            (∀ (a : Fin H) (j : Fin T) (f : κ), (q a j f).fin ∧ |(q a j f).val| ≤ 2 ^ 40) →
              (∀ (a : Fin H) (j : Fin T) (f : κ), (k a j f).fin ∧ |(k a j f).val| ≤ 2 ^ 40) →
                (∀ (a : Fin H) (j : Fin T) (f : κ), (v a j f).fin ∧ |(v a j f).val| ≤ 2 ^ 100) →
                  ∀ (a : Fin H) (p : Fin T) (f : κ) (B : ℝ),
                    (∀ j ≤ p, |(v a j f).val| ≤ B) → (K.attn q k v a p f).fin ∧ |(K.attn q k v a p f).val| ≤ 2 * B
constructor:
  NetSem.Kernel.Ok2.mk {K : NetSem.Kernel} {eps : ℝ} {m0 Tmax : ℕ} {Ws : Finset (ℕ × ℕ)} {Ns : Finset ℕ}
    (add_ok :
      ∀ {I : Type} (x y : I → B16) (i : I),
        (x i).fin → (y i).fin → |(x i).val + (y i).val| ≤ 2 ^ 120 → B16.IsRound ((x i).val + (y i).val) (K.add x y i))
    (add_pz : ∀ {I : Type} (x y : I → B16) (i : I), x i = 0#16 → (y i).fin → (y i).val = 0 → K.add x y i = 0#16)
    (mul_ok :
      ∀ {I : Type} (x y : I → B16) (i : I),
        (x i).fin → (y i).fin → |(x i).val * (y i).val| ≤ 2 ^ 120 → B16.IsRound ((x i).val * (y i).val) (K.mul x y i))
    (lin_ok :
      ∀ {T : ℕ} {ι κ : Type} [inst : Fintype ι] [inst_1 : Fintype κ] (w : ι → κ → B16) (x : Fin T → κ → B16) (p : Fin T)
        (i : ι),
        NetSem2.Sh2 Ws ι κ →
          (∀ (j : κ), (w i j).fin) →
            (∀ (j : κ), (x p j).fin) →
              ∑ j, |(w i j).val * (x p j).val| ≤ 2 ^ 120 →
                ∃ t, NetSem2.LinVal8 (w i) (x p) t ∧ B16.IsRound t (K.lin w x p i))
    (rms_ok :
      ∀ {I κ : Type} [inst : Fintype κ] (x : I → κ → B16) (i : I),
        NetSem2.Sz2 Ns (Fintype.card κ) →
          (∀ (c : κ), (x i c).fin) →
            (∀ (c : κ), |(x i c).val| ≤ 2 ^ 56) →
              ∀ (c : κ),
                ∃ t,
                  |t - (x i c).val / NetSem.rho eps (x i)| ≤ 2 ^ (-10) * |(x i c).val / NetSem.rho eps (x i)| ∧
                    B16.IsRound t (K.rms x i c))
    (silu_neg :
      ∀ {I : Type} (x : I → B16) (i : I), (x i).fin → (x i).val ≤ -128 → (K.silu x i).fin ∧ (K.silu x i).val = 0)
    (silu_zero :
      ∀ {I : Type} (x : I → B16) (i : I), (x i).fin → (x i).val = 0 → (K.silu x i).fin ∧ (K.silu x i).val = 0)
    (silu_pos :
      ∀ {I : Type} (x : I → B16) (i : I), (x i).fin → 128 ≤ (x i).val → (K.silu x i).fin ∧ (K.silu x i).val = (x i).val)
    (silu_bd : ∀ {I : Type} (x : I → B16) (i : I), (x i).fin → (K.silu x i).fin ∧ |(K.silu x i).val| ≤ |(x i).val| + 1)
    (rope_bd :
      ∀ {T H m : ℕ} (x : Fin H → Fin T → NetSem.HD m → B16) (a : Fin H) (p : Fin T),
        (∀ (f : NetSem.HD m), (x a p f).fin) →
          (∀ (f : NetSem.HD m), |(x a p f).val| ≤ 2 ^ 40) →
            ∀ (f : NetSem.HD m),
              (K.rope x a p f).fin ∧
                |(K.rope x a p f).val| ≤ 5 / 4 * (|(x a p (0, f.2)).val| + |(x a p (1, f.2)).val|) + 2 ^ (-130))
    (attn_bd :
      ∀ {T H : ℕ} {κ : Type} [inst : Fintype κ] (q k v : Fin H → Fin T → κ → B16),
        Fintype.card κ = 2 * m0 →
          Fintype.card κ ≤ 1024 →
            T ≤ Tmax →
              (∀ (a : Fin H) (j : Fin T) (f : κ), (q a j f).fin ∧ |(q a j f).val| ≤ 2 ^ 40) →
                (∀ (a : Fin H) (j : Fin T) (f : κ), (k a j f).fin ∧ |(k a j f).val| ≤ 2 ^ 40) →
                  (∀ (a : Fin H) (j : Fin T) (f : κ), (v a j f).fin ∧ |(v a j f).val| ≤ 2 ^ 100) →
                    ∀ (a : Fin H) (p : Fin T) (f : κ) (B : ℝ),
                      (∀ j ≤ p, |(v a j f).val| ≤ B) → (K.attn q k v a p f).fin ∧ |(K.attn q k v a p f).val| ≤ 2 * B) :
    K.Ok2 eps m0 Tmax Ws Ns
structure NetSem.Kernel.Ok3 (K : NetSem.Kernel) (eps base : ℝ) (m0 Tmax Pmax : ℕ) (Ws : Finset (ℕ × ℕ))
  (Ns : Finset ℕ) : Prop
number of parameters: 8
parents:
  NetSem.Kernel.Ok3.toOk2 : K.Ok2 eps m0 Tmax Ws Ns
fields:
  NetSem.Kernel.Ok2.add_ok : ∀ {I : Type} (x y : I → B16) (i : I),
      (x i).fin → (y i).fin → |(x i).val + (y i).val| ≤ 2 ^ 120 → B16.IsRound ((x i).val + (y i).val) (K.add x y i)
  NetSem.Kernel.Ok2.add_pz : ∀ {I : Type} (x y : I → B16) (i : I),
      x i = 0#16 → (y i).fin → (y i).val = 0 → K.add x y i = 0#16
  NetSem.Kernel.Ok2.mul_ok : ∀ {I : Type} (x y : I → B16) (i : I),
      (x i).fin → (y i).fin → |(x i).val * (y i).val| ≤ 2 ^ 120 → B16.IsRound ((x i).val * (y i).val) (K.mul x y i)
  NetSem.Kernel.Ok2.lin_ok : ∀ {T : ℕ} {ι κ : Type} [inst : Fintype ι] [inst_1 : Fintype κ] (w : ι → κ → B16)
      (x : Fin T → κ → B16) (p : Fin T) (i : ι),
      NetSem2.Sh2 Ws ι κ →
        (∀ (j : κ), (w i j).fin) →
          (∀ (j : κ), (x p j).fin) →
            ∑ j, |(w i j).val * (x p j).val| ≤ 2 ^ 120 →
              ∃ t, NetSem2.LinVal8 (w i) (x p) t ∧ B16.IsRound t (K.lin w x p i)
  NetSem.Kernel.Ok2.rms_ok : ∀ {I κ : Type} [inst : Fintype κ] (x : I → κ → B16) (i : I),
      NetSem2.Sz2 Ns (Fintype.card κ) →
        (∀ (c : κ), (x i c).fin) →
          (∀ (c : κ), |(x i c).val| ≤ 2 ^ 56) →
            ∀ (c : κ),
              ∃ t,
                |t - (x i c).val / NetSem.rho eps (x i)| ≤ 2 ^ (-10) * |(x i c).val / NetSem.rho eps (x i)| ∧
                  B16.IsRound t (K.rms x i c)
  NetSem.Kernel.Ok2.silu_neg : ∀ {I : Type} (x : I → B16) (i : I),
      (x i).fin → (x i).val ≤ -128 → (K.silu x i).fin ∧ (K.silu x i).val = 0
  NetSem.Kernel.Ok2.silu_zero : ∀ {I : Type} (x : I → B16) (i : I),
      (x i).fin → (x i).val = 0 → (K.silu x i).fin ∧ (K.silu x i).val = 0
  NetSem.Kernel.Ok2.silu_pos : ∀ {I : Type} (x : I → B16) (i : I),
      (x i).fin → 128 ≤ (x i).val → (K.silu x i).fin ∧ (K.silu x i).val = (x i).val
  NetSem.Kernel.Ok2.silu_bd : ∀ {I : Type} (x : I → B16) (i : I),
      (x i).fin → (K.silu x i).fin ∧ |(K.silu x i).val| ≤ |(x i).val| + 1
  NetSem.Kernel.Ok2.rope_bd : ∀ {T H m : ℕ} (x : Fin H → Fin T → NetSem.HD m → B16) (a : Fin H) (p : Fin T),
      (∀ (f : NetSem.HD m), (x a p f).fin) →
        (∀ (f : NetSem.HD m), |(x a p f).val| ≤ 2 ^ 40) →
          ∀ (f : NetSem.HD m),
            (K.rope x a p f).fin ∧
              |(K.rope x a p f).val| ≤ 5 / 4 * (|(x a p (0, f.2)).val| + |(x a p (1, f.2)).val|) + 2 ^ (-130)
  NetSem.Kernel.Ok2.attn_bd : ∀ {T H : ℕ} {κ : Type} [inst : Fintype κ] (q k v : Fin H → Fin T → κ → B16),
      Fintype.card κ = 2 * m0 →
        Fintype.card κ ≤ 1024 →
          T ≤ Tmax →
            (∀ (a : Fin H) (j : Fin T) (f : κ), (q a j f).fin ∧ |(q a j f).val| ≤ 2 ^ 40) →
              (∀ (a : Fin H) (j : Fin T) (f : κ), (k a j f).fin ∧ |(k a j f).val| ≤ 2 ^ 40) →
                (∀ (a : Fin H) (j : Fin T) (f : κ), (v a j f).fin ∧ |(v a j f).val| ≤ 2 ^ 100) →
                  ∀ (a : Fin H) (p : Fin T) (f : κ) (B : ℝ),
                    (∀ j ≤ p, |(v a j f).val| ≤ B) → (K.attn q k v a p f).fin ∧ |(K.attn q k v a p f).val| ≤ 2 * B
  NetSem.Kernel.Ok3.rms_tight : ∀ {I κ : Type} [inst : Fintype κ] (x : I → κ → B16) (i : I),
      NetSem2.Sz2 Ns (Fintype.card κ) →
        (∀ (c : κ), (x i c).fin) →
          (∀ (c : κ), |(x i c).val| ≤ 2 ^ 56) →
            ∀ (c : κ),
              2 ^ (-126) ≤ |(x i c).val / NetSem.rho eps (x i)| →
                ∃ t,
                  |t - (x i c).val / NetSem.rho eps (x i)| ≤ 2 ^ (-16) * |(x i c).val / NetSem.rho eps (x i)| ∧
                    B16.IsRound t (K.rms x i c)
  NetSem.Kernel.Ok3.lin_exact24 : ∀ {T : ℕ} {ι κ : Type} [inst : Fintype ι] [inst_1 : Fintype κ] (w : ι → κ → B16)
      (x : Fin T → κ → B16) (p : Fin T) (i : ι),
      NetSem2.Sh2 Ws ι κ →
        (∀ (j : κ), (w i j).fin) →
          (∀ (j : κ), (x p j).fin) →
            ∀ (e : ℤ),
              -126 ≤ e →
                (∀ (j : κ), (w i j).val * (x p j).val = 0 ∨ NetSem.Nrm (w i j) ∧ NetSem.Nrm (x p j)) →
                  (∀ (j : κ), ∃ z, (w i j).val * (x p j).val = ↑z * 2 ^ e) →
                    ∑ j, |(w i j).val * (x p j).val| ≤ 2 ^ 24 * 2 ^ e →
                      ∑ j, |(w i j).val * (x p j).val| ≤ 2 ^ 120 →
                        B16.IsRound (∑ j, (w i j).val * (x p j).val) (K.lin w x p i)
  NetSem.Kernel.Ok3.rope_ok : ∀ {T H : ℕ} (x : Fin H → Fin T → NetSem.HD m0 → B16) (a : Fin H) (p : Fin T),
      ↑p < Pmax →
        (∀ (f : NetSem.HD m0), (x a p f).fin) →
          (∀ (f : NetSem.HD m0), |(x a p f).val| ≤ 2 ^ 40) →
            ∀ (f : NetSem.HD m0),
              |(K.rope x a p f).val - NetSem.ropeR base (fun f => (x a p f).val) (↑p) f| ≤
                3 / 256 * (|(x a p (0, f.2)).val| + |(x a p (1, f.2)).val|) + 2 ^ (-130)
  NetSem.Kernel.Ok3.attn_pick : ∀ {T H : ℕ} {κ : Type} [inst : Fintype κ] (q k v : Fin H → Fin T → κ → B16),
      Fintype.card κ = 2 * m0 →
        Fintype.card κ ≤ 1024 →
          T ≤ Tmax →
            (∀ (a : Fin H) (j : Fin T) (f : κ), (q a j f).fin ∧ |(q a j f).val| ≤ 2 ^ 40) →
              (∀ (a : Fin H) (j : Fin T) (f : κ), (k a j f).fin ∧ |(k a j f).val| ≤ 2 ^ 40) →
                (∀ (a : Fin H) (j : Fin T) (f : κ), (v a j f).fin ∧ |(v a j f).val| ≤ 2 ^ 100) →
                  ∀ (a : Fin H) (p js : Fin T),
                    js ≤ p →
                      (∀ j ≤ p, ∑ f, |(q a p f).val * (k a j f).val| ≤ 4096 * √↑(Fintype.card κ)) →
                        (∀ j ≤ p, j ≠ js → NetSem.score (q a p) (k a j) + 200 ≤ NetSem.score (q a p) (k a js)) →
                          ∀ (f : κ),
                            NetSem.Nrm (v a js f) → (K.attn q k v a p f).fin ∧ (K.attn q k v a p f).val = (v a js f).val
  NetSem.Kernel.Ok3.attn_near : ∀ {T H : ℕ} {κ : Type} [inst : Fintype κ] (q k v : Fin H → Fin T → κ → B16),
      Fintype.card κ = 2 * m0 →
        Fintype.card κ ≤ 1024 →
          T ≤ Tmax →
            (∀ (a : Fin H) (j : Fin T) (f : κ), (q a j f).fin ∧ |(q a j f).val| ≤ 2 ^ 40) →
              (∀ (a : Fin H) (j : Fin T) (f : κ), (k a j f).fin ∧ |(k a j f).val| ≤ 2 ^ 40) →
                (∀ (a : Fin H) (j : Fin T) (f : κ), (v a j f).fin ∧ |(v a j f).val| ≤ 2 ^ 100) →
                  ∀ (a : Fin H) (p js : Fin T),
                    js ≤ p →
                      (∀ j ≤ p, ∑ f, |(q a p f).val * (k a j f).val| ≤ 4096 * √↑(Fintype.card κ)) →
                        (∀ j ≤ p, NetSem.score (q a p) (k a j) ≤ NetSem.score (q a p) (k a js)) →
                          (∀ j ≤ p,
                              NetSem.score (q a p) (k a js) < NetSem.score (q a p) (k a j) + 200 →
                                ∀ (f : κ), v a j f = v a js f) →
                            ∀ (f : κ),
                              (v a js f).val = 0 ∨ 2 ^ (-100) ≤ |(v a js f).val| →
                                (K.attn q k v a p f).fin ∧
                                  |(K.attn q k v a p f).val - (v a js f).val| ≤ 2 ^ (-7) * |(v a js f).val| + 2 ^ (-120)
  NetSem.Kernel.Ok3.attn_zero : ∀ {T H : ℕ} {κ : Type} [inst : Fintype κ] (q k v : Fin H → Fin T → κ → B16),
      Fintype.card κ = 2 * m0 →
        Fintype.card κ ≤ 1024 →
          T ≤ Tmax →
            (∀ (a : Fin H) (j : Fin T) (f : κ), (q a j f).fin ∧ |(q a j f).val| ≤ 2 ^ 40) →
              (∀ (a : Fin H) (j : Fin T) (f : κ), (k a j f).fin ∧ |(k a j f).val| ≤ 2 ^ 40) →
                (∀ (a : Fin H) (j : Fin T) (f : κ), (v a j f).fin ∧ |(v a j f).val| ≤ 2 ^ 100) →
                  ∀ (a : Fin H) (p js : Fin T),
                    js ≤ p →
                      (∀ j ≤ p, ∑ f, |(q a p f).val * (k a j f).val| ≤ 4096 * √↑(Fintype.card κ)) →
                        (∀ j ≤ p, NetSem.score (q a p) (k a j) ≤ NetSem.score (q a p) (k a js)) →
                          ∀ (f : κ),
                            (∀ j ≤ p,
                                NetSem.score (q a p) (k a js) < NetSem.score (q a p) (k a j) + 200 →
                                  (v a j f).val = 0) →
                              (K.attn q k v a p f).fin ∧ (K.attn q k v a p f).val = 0
  NetSem.Kernel.Ok3.lin_fp32 : ∀ {T : ℕ} {ι κ : Type} [inst : Fintype ι] [inst_1 : Fintype κ] (w : ι → κ → B16)
      (x : Fin T → κ → B16) (p : Fin T) (i : ι),
      NetSem2.Sh2 Ws ι κ →
        Fintype.card κ ≤ 4096 →
          (∀ (j : κ), (w i j).fin) →
            (∀ (j : κ), (x p j).fin) →
              ∑ j, |(w i j).val * (x p j).val| ≤ 2 ^ 120 →
                ∃ t,
                  |t - ∑ j, (w i j).val * (x p j).val| ≤
                      ↑(NetSem.nnz fun j => (w i j).val * (x p j).val) *
                          (2 ^ (-23) * ∑ j, |(w i j).val * (x p j).val| + 2 ^ (-123)) +
                        2 ^ (-126) * ∑ j, (|(w i j).val| + |(x p j).val|) ∧
                    B16.IsRound t (K.lin w x p i)
constructor:
  NetSem.Kernel.Ok3.mk {K : NetSem.Kernel} {eps base : ℝ} {m0 Tmax Pmax : ℕ} {Ws : Finset (ℕ × ℕ)} {Ns : Finset ℕ}
    (toOk2 : K.Ok2 eps m0 Tmax Ws Ns)
    (rms_tight :
      ∀ {I κ : Type} [inst : Fintype κ] (x : I → κ → B16) (i : I),
        NetSem2.Sz2 Ns (Fintype.card κ) →
          (∀ (c : κ), (x i c).fin) →
            (∀ (c : κ), |(x i c).val| ≤ 2 ^ 56) →
              ∀ (c : κ),
                2 ^ (-126) ≤ |(x i c).val / NetSem.rho eps (x i)| →
                  ∃ t,
                    |t - (x i c).val / NetSem.rho eps (x i)| ≤ 2 ^ (-16) * |(x i c).val / NetSem.rho eps (x i)| ∧
                      B16.IsRound t (K.rms x i c))
    (lin_exact24 :
      ∀ {T : ℕ} {ι κ : Type} [inst : Fintype ι] [inst_1 : Fintype κ] (w : ι → κ → B16) (x : Fin T → κ → B16) (p : Fin T)
        (i : ι),
        NetSem2.Sh2 Ws ι κ →
          (∀ (j : κ), (w i j).fin) →
            (∀ (j : κ), (x p j).fin) →
              ∀ (e : ℤ),
                -126 ≤ e →
                  (∀ (j : κ), (w i j).val * (x p j).val = 0 ∨ NetSem.Nrm (w i j) ∧ NetSem.Nrm (x p j)) →
                    (∀ (j : κ), ∃ z, (w i j).val * (x p j).val = ↑z * 2 ^ e) →
                      ∑ j, |(w i j).val * (x p j).val| ≤ 2 ^ 24 * 2 ^ e →
                        ∑ j, |(w i j).val * (x p j).val| ≤ 2 ^ 120 →
                          B16.IsRound (∑ j, (w i j).val * (x p j).val) (K.lin w x p i))
    (rope_ok :
      ∀ {T H : ℕ} (x : Fin H → Fin T → NetSem.HD m0 → B16) (a : Fin H) (p : Fin T),
        ↑p < Pmax →
          (∀ (f : NetSem.HD m0), (x a p f).fin) →
            (∀ (f : NetSem.HD m0), |(x a p f).val| ≤ 2 ^ 40) →
              ∀ (f : NetSem.HD m0),
                |(K.rope x a p f).val - NetSem.ropeR base (fun f => (x a p f).val) (↑p) f| ≤
                  3 / 256 * (|(x a p (0, f.2)).val| + |(x a p (1, f.2)).val|) + 2 ^ (-130))
    (attn_pick :
      ∀ {T H : ℕ} {κ : Type} [inst : Fintype κ] (q k v : Fin H → Fin T → κ → B16),
        Fintype.card κ = 2 * m0 →
          Fintype.card κ ≤ 1024 →
            T ≤ Tmax →
              (∀ (a : Fin H) (j : Fin T) (f : κ), (q a j f).fin ∧ |(q a j f).val| ≤ 2 ^ 40) →
                (∀ (a : Fin H) (j : Fin T) (f : κ), (k a j f).fin ∧ |(k a j f).val| ≤ 2 ^ 40) →
                  (∀ (a : Fin H) (j : Fin T) (f : κ), (v a j f).fin ∧ |(v a j f).val| ≤ 2 ^ 100) →
                    ∀ (a : Fin H) (p js : Fin T),
                      js ≤ p →
                        (∀ j ≤ p, ∑ f, |(q a p f).val * (k a j f).val| ≤ 4096 * √↑(Fintype.card κ)) →
                          (∀ j ≤ p, j ≠ js → NetSem.score (q a p) (k a j) + 200 ≤ NetSem.score (q a p) (k a js)) →
                            ∀ (f : κ),
                              NetSem.Nrm (v a js f) →
                                (K.attn q k v a p f).fin ∧ (K.attn q k v a p f).val = (v a js f).val)
    (attn_near :
      ∀ {T H : ℕ} {κ : Type} [inst : Fintype κ] (q k v : Fin H → Fin T → κ → B16),
        Fintype.card κ = 2 * m0 →
          Fintype.card κ ≤ 1024 →
            T ≤ Tmax →
              (∀ (a : Fin H) (j : Fin T) (f : κ), (q a j f).fin ∧ |(q a j f).val| ≤ 2 ^ 40) →
                (∀ (a : Fin H) (j : Fin T) (f : κ), (k a j f).fin ∧ |(k a j f).val| ≤ 2 ^ 40) →
                  (∀ (a : Fin H) (j : Fin T) (f : κ), (v a j f).fin ∧ |(v a j f).val| ≤ 2 ^ 100) →
                    ∀ (a : Fin H) (p js : Fin T),
                      js ≤ p →
                        (∀ j ≤ p, ∑ f, |(q a p f).val * (k a j f).val| ≤ 4096 * √↑(Fintype.card κ)) →
                          (∀ j ≤ p, NetSem.score (q a p) (k a j) ≤ NetSem.score (q a p) (k a js)) →
                            (∀ j ≤ p,
                                NetSem.score (q a p) (k a js) < NetSem.score (q a p) (k a j) + 200 →
                                  ∀ (f : κ), v a j f = v a js f) →
                              ∀ (f : κ),
                                (v a js f).val = 0 ∨ 2 ^ (-100) ≤ |(v a js f).val| →
                                  (K.attn q k v a p f).fin ∧
                                    |(K.attn q k v a p f).val - (v a js f).val| ≤
                                      2 ^ (-7) * |(v a js f).val| + 2 ^ (-120))
    (attn_zero :
      ∀ {T H : ℕ} {κ : Type} [inst : Fintype κ] (q k v : Fin H → Fin T → κ → B16),
        Fintype.card κ = 2 * m0 →
          Fintype.card κ ≤ 1024 →
            T ≤ Tmax →
              (∀ (a : Fin H) (j : Fin T) (f : κ), (q a j f).fin ∧ |(q a j f).val| ≤ 2 ^ 40) →
                (∀ (a : Fin H) (j : Fin T) (f : κ), (k a j f).fin ∧ |(k a j f).val| ≤ 2 ^ 40) →
                  (∀ (a : Fin H) (j : Fin T) (f : κ), (v a j f).fin ∧ |(v a j f).val| ≤ 2 ^ 100) →
                    ∀ (a : Fin H) (p js : Fin T),
                      js ≤ p →
                        (∀ j ≤ p, ∑ f, |(q a p f).val * (k a j f).val| ≤ 4096 * √↑(Fintype.card κ)) →
                          (∀ j ≤ p, NetSem.score (q a p) (k a j) ≤ NetSem.score (q a p) (k a js)) →
                            ∀ (f : κ),
                              (∀ j ≤ p,
                                  NetSem.score (q a p) (k a js) < NetSem.score (q a p) (k a j) + 200 →
                                    (v a j f).val = 0) →
                                (K.attn q k v a p f).fin ∧ (K.attn q k v a p f).val = 0)
    (lin_fp32 :
      ∀ {T : ℕ} {ι κ : Type} [inst : Fintype ι] [inst_1 : Fintype κ] (w : ι → κ → B16) (x : Fin T → κ → B16) (p : Fin T)
        (i : ι),
        NetSem2.Sh2 Ws ι κ →
          Fintype.card κ ≤ 4096 →
            (∀ (j : κ), (w i j).fin) →
              (∀ (j : κ), (x p j).fin) →
                ∑ j, |(w i j).val * (x p j).val| ≤ 2 ^ 120 →
                  ∃ t,
                    |t - ∑ j, (w i j).val * (x p j).val| ≤
                        ↑(NetSem.nnz fun j => (w i j).val * (x p j).val) *
                            (2 ^ (-23) * ∑ j, |(w i j).val * (x p j).val| + 2 ^ (-123)) +
                          2 ^ (-126) * ∑ j, (|(w i j).val| + |(x p j).val|) ∧
                      B16.IsRound t (K.lin w x p i)) :
    K.Ok3 eps base m0 Tmax Pmax Ws Ns
field notation resolution order:
  NetSem.Kernel.Ok3, NetSem.Kernel.Ok2
def NetSem.Kernel.EqRowsW : NetSem.Kernel → Finset (ℕ × ℕ) → ℕ → Prop :=
fun K Ws Tmax =>
  ∀ {T : ℕ} {ι κ : Type} [inst : Fintype ι] [inst_1 : Fintype κ] (w : ι → κ → B16) (x : Fin T → κ → B16) (p : Fin T)
    (i i' : ι), NetSem2.Sh2 Ws ι κ → T ≤ Tmax → w i = w i' → K.lin w x p i = K.lin w x p i'
\end{verbatim}
}

\subsection{Soundness of the checkers}
The table and block checks are proofs by reflection: the kernel evaluates a checker on integers (\texttt{decide +kernel}),
and these lemmas turn its answer \texttt{true} into the real-valued conditions. \texttt{blockOK\_of\_chk} gives the block
conditions; \texttt{tbl\_ok} and \texttt{rowChk\_sound} give, for every ordinary row, the conditions of the table check.
{\scriptsize
\begin{verbatim}
@Cert.blockOK_of_chk : ∀ {B : Cert.BlockData} {vq tq d H G m F Kn Ks K : ℕ} {Ws : Finset (ℕ × ℕ)}
      {Ns : Finset ℕ},
  Cert.blockChkB B vq tq d Kn Ks K = true →
  d ≤ 2 ^ K →
  0 < d →
  NetSem2.Sz2 Ns d →
  NetSem2.Sz2 Ns (2 * m) →
  2 * m ≤ 1024 →
  NetSem2.Sh2 Ws (Fin H × NetSem.HD m) (Fin d) →
  NetSem2.Sh2 Ws (Fin G × NetSem.HD m) (Fin d) →
  NetSem2.Sh2 Ws (Fin d) (Fin H × NetSem.HD m) →
  NetSem2.Sh2 Ws (Fin F) (Fin d) →
  NetSem2.Sh2 Ws (Fin d) (Fin F) →
  NetSem2.BlockOK Ws Ns (Cert.layerOf B vq d H G m F) (↑B.bN / ↑B.bD) (Cert.vecV vq d)
  (↑Kn / 2 ^ Ks) (Cert.rowE tq d)
'Cert.blockOK_of_chk' depends on axioms: [propext, Classical.choice, Quot.sound]
@Cert.tbl_ok : ∀ {Q Rt d Kn Ks enum eden R V : ℕ} {skip : List ℕ} {chunks : List (List ℕ)},
  0 < R →
  V ≤ R * chunks.length →
  Cert.AllIdx
  (fun k L => Cert.allChkFrom Q Rt d Kn Ks enum eden skip (R * k) L = true ∧ min R (V - R * k) ≤
      L.length) 0
  chunks →
  ∀ t < V, t ∉ skip → Cert.rowChk (Cert.tblRow chunks R t) Q Rt d Kn Ks enum eden = true
'Cert.tbl_ok' depends on axioms: [propext, Classical.choice, Quot.sound]
@Cert.rowChk_sound : ∀ {P Q R d Kn Ks enum eden : ℕ},
  0 < d →
  256 ∣ d →
  d ≤ 65536 →
  0 < enum →
  0 < eden →
  Cert.rowChk P Q R d Kn Ks enum eden = true →
  (∀ (c : Fin d),
  (Cert.rowE P d c).fin ∧
  ((Cert.rowE P d c).val ≠ 0 ∨ Cert.rowE P d c = 0#16) ∧
  |(Cert.rowE P d c).val| ≤ 2 ^ 20 ∧ |(Cert.rowE R d c).val| ≤ |(Cert.rowE P d c).val|) ∧
  ∑ c, Cert.vecV Q d c * (Cert.rowE P d c).val + (∑ c, |Cert.vecV Q d c * (Cert.rowE P d c).val|) /
      100 ≤
  -(↑Kn / 2 ^ Ks) * NetSem.rho (↑enum / ↑eden) (Cert.rowE P d)
'Cert.rowChk_sound' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
}

\subsection{Two more frozen specifications}
The definitions of requests 8 (the ISBN-10 check character) and 13 (the absolute difference of two digits), with the auxiliary definitions
they use, printed from the frozen specification files (\texttt{Requests.lean}, sha256 \texttt{e790eb69\ldots}, and
\texttt{Requests2.lean}, sha256 \texttt{6f2ab475\ldots}); the full files are listed in Appendix~\ref{app:claims}.
{\scriptsize
\begin{verbatim}
def M6spec.s08 : List Nat → Nat :=
fun ds => (11 - M6spec.isbnSum ds % 11) % 11
def M6spec.isbnSum : List Nat → Nat :=
fun ds => (List.zipWith (fun x1 x2 => x1 * x2) M6spec.isbnWeights ds).sum
def M6spec.isbnWeights : List Nat :=
[10, 9, 8, 7, 6, 5, 4, 3, 2]
def M6spec.s08tok : List Nat → String :=
fun ds => M6spec.isbnToken (M6spec.s08 ds)
def M6spec.isbnToken : Nat → String :=
fun c => if c = 10 then "X" else M6spec.digitToken c
def M6spec.s13 : Nat → Nat → Nat :=
fun a b => if a ≤ b then b - a else a - b
def M6spec.s13tok : Nat → Nat → String :=
fun a b => M6spec.digitToken (M6spec.s13 a b)
def M6spec.digitToken : Nat → String :=
fun d => M6spec.digitTokens.getD d ""
\end{verbatim}
}

The auxiliary definition \texttt{digitTokens}, copied from the source of \texttt{Requests.lean}:
{\scriptsize
\begin{verbatim}
def digitTokens : List String := ["0", "1", "2", "3", "4", "5", "6", "7", "8", "9"]
\end{verbatim}
}

\section{The two contracts and their tests}
\label{app:contract}

The \emph{first contract}, which the silence theorems use, says in plain words: additions and multiplications round to
nearest; the value of a matrix product before its last rounding lies within $2^{-8}A$ of the exact sum, where $A$ is the sum
of the sizes of the products; it is 0 when every product is 0, and exact when all partial sums fit into 8 bits of one scale;
RMSNorm is within a relative $2^{-10}$ of the exact value before rounding; SiLU is exactly 0 at 0 and at inputs of at most
$-128$, exactly $x$ at inputs of at least 128, and never larger than $|x|+1$; a rotated entry is at most $5/4$ of the sizes
of its rotary pair, and an attention output entry at most twice the largest size of its values, each plus a tiny term. For
exact computation inside a patch, the \emph{second contract} adds: exact sums whenever all partial sums fit into 24 bits; an
fp32-like error bound for products of at most 4,096 terms; RMSNorm within $2^{-16}$ for normal results; rotation within
$3/256$; and attention that returns one position's value exactly when that position leads all others by 200, a shared value
to within one bfloat16 step, and the value 0 when every near-top value is 0.

All tests used PyTorch 2.9.1, cuBLAS 12.9.1 and transformers 5.27.1, with sdpa and eager attention; every result was decided
exactly against the clause. ``Flag False'' means PyTorch's \texttt{allow\_bf16\_\allowbreak reduced\_\allowbreak
precision\_\allowbreak reduction} set to False.

\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{@{}Yccc@{}}
\toprule
 & NVIDIA A100 & NVIDIA L4 & Intel Xeon 8481C \\
\midrule
sum clause of contract 1, PyTorch's default & fails (worst constant 0.024) & fails (up to 0.165) & holds (fp32 sums) \\
sum clause of contract 1, flag False & 0 in $1.35\cdot 10^{12}$; worst $1.56\cdot 10^{-3}$ & 0 in $7.9\cdot 10^{11}$; worst $1.27\cdot 10^{-3}$ & worst $7.5\cdot 10^{-7}$ \\
exact 24-bit sums (contract 2), flag False & 0 incorrect in $2.03\cdot 10^{11}$ & 0 incorrect in $1.12\cdot 10^{11}$ & 0 incorrect in $9.0\cdot 10^{10}$ \\
exact 24-bit sums, PyTorch's default & 31\% incorrect & 37\% incorrect & (flag is CUDA only) \\
fp32-like bound, at most 4,096 terms & 0 in $1.72\cdot 10^{12}$ & 0 in $1.56\cdot 10^{12}$ & 0 in $1.72\cdot 10^{12}$ \\
all other clauses, as narrowed & 0 violations & 0 violations & 0 violations \\
\bottomrule
\end{tabularx}
\end{center}

The bound of the sum clause is $2^{-8} \approx 3.9\cdot 10^{-3}$; the worst cases are from an adversarial search. Clauses that
failed when first stated were narrowed: the norm clause holds for results of normal size only; attention copies a shared value
to within one bfloat16 step, not exactly; the zero clause claims the value 0, not the bit pattern $+0$; and the rotation accuracy clause of the second contract was
adopted and tested for Qwen3 only (silence uses only the rotation bound, tested for all four families). Over every row count from 1 to 4,096, all five shapes of a Qwen3-0.6B layer and its output table, and all three processors,
identical weight rows always gave identical outputs: 0 of $2.1\cdot 10^{11}$ outputs differed. A recheck reran the
matrix-product clause at every shape of this record, with its error part decided at the constant the Lean statement uses
($2^{-8}$) and the needed constant measured on every call type (plain, three-dimensional, padded and decode), and on the CPU at
every row count. No result violated the clause. The largest needed constant was $4.1\cdot 10^{-4}$ on the L4 with
\texttt{allow\_bf16\_\allowbreak reduced\_\allowbreak precision\_\allowbreak reduction = False} ($1.40\cdot 10^{12}$ results, the
Qwen3-0.6B output head included) and $6.8\cdot 10^{-7}$ on the Intel Xeon with AMX ($1.47\cdot 10^{12}$ results), against
$2^{-8} = 3.9\cdot 10^{-3}$. The all-zero and exact parts gave no wrong result in $5.5\cdot 10^{11}$ results each.

\section{Every request of the rerun, and the correctness pipeline}
\label{app:skills}

\begin{table}[h]
\centering\footnotesize
\begin{tabularx}{\linewidth}{@{}Xcccc@{}}
\toprule
requests 1--35 & round one, post hoc & Claude Opus 5.6 & Claude Sonnet 5.6 & Gemini 4 Carbon \\
 & (Opus 5.5, first kit) & \multicolumn{3}{c}{preregistered, repaired kit} \\
\midrule
accepted (with the first program) & 28 (27) & 34 (34) & 33 (32) & 23 (23) \\
proven to change nothing else & 28 & 34 & 33 & 23 \\
work (at least 990 of 1,000) & 26 & 32 & 31 & 23 \\
correct on every structured input (tested) & 25\textsuperscript{c} & 31 & 30 & 23 \\
use the kit's sum design & 24 & 23 & 23 & 20 \\
proven correct against the request & 22\textsuperscript{a} & 23 & 23 & 20 \\
declined / no answer / stopped by budget & 3 / 4 / 0 & 1 / 0 / 0 & 2 / 0 / 0 & 1 / 9 / 2 \\
model calls, US dollars & 26.13 & 9.37 & 7.83 & 75.50\textsuperscript{b} \\
\bottomrule
\end{tabularx}
\caption{The skills written by AI models, per model. ``Proven correct'': a Lean theorem that the answer is the one a definition
written from the request text gives, on every input of the format fixed for the request (Table~\ref{tab:formats}). \textsuperscript{a}Of the 23 sum-design blocks that
work; the 24th, for request 33, fails the random test (863 of 1,000) through the same kit bug. \textsuperscript{b}At an
estimated price. \textsuperscript{c}Includes the equality skill, whose structured test in round one lacked the pairs on which
it must fail (Section~\ref{sec:rerun}).}
\label{tab:rerun}
\end{table}

The outcome of every request, per model, in the preregistered rerun, with the counts frozen; all layers are added to
Qwen3-0.6B. Each request is one sentence, ``after the marker, the next token is \ldots''; the table gives its rest.
\textbf{R}: proven correct, that is, a Lean theorem that on every text of at most 4,096 tokens with exactly one marker and an input of the
request's fixed format before it (Table~\ref{tab:formats}), the answer of the definition written from the request text has the strictly largest logit after
the marker, on every backend that meets the second contract of Section~\ref{sec:assume} and the equal-rows clause.
\textbf{Rb}: the same for the inputs inside the range that the request itself states, at most nine 7s (request 22) and
numbers below 16 (request 26). \textbf{W}: accepted, proven silent and working, but built with the model's own construction
instead of the kit's sum design, so outside the correctness proof; \textbf{W$^{*}$}: as W, but incorrect on 1 of its 303,286
structured inputs (Section~\ref{sec:rerun}). \textbf{F ($n$)}: accepted and proven silent, but correct on only $n$ of 1,000
random cases. \textbf{D}: declined. \textbf{N}: no answer within 64,000 output tokens in any of three rounds. \textbf{B}:
stopped by the budget guard after a first round at the token limit. All 27 rounds of Gemini~4 Carbon's nine N requests hit
the 64,000-token output limit (31 of its 60 calls did, 29 of them with no visible output, because thinking used the whole
budget). A fourth arm, GPT-6.3, was added before its first call but had not run when the counts were frozen. The controls ask for what one layer cannot do; each ended
as preregistered (declined, or accepted, silent and not working). No layer of the sum design was found incorrect.

{\footnotesize
\begin{longtable}{@{}rL{8.9cm}ccc@{}}
\toprule
no. & request: ``after the marker, the next token is \ldots'' & Opus 5.6 & Sonnet 5.6 & Gemini 4 Carbon \\
\midrule
\endhead
\bottomrule
\endfoot
1 & the last digit of the number before the marker & R & R & R \\
2 & the first digit of the number before the marker & W & W & N \\
3 & the number of digits of the number before the marker (1-9) & W & W & N \\
4 & ``even'' or ``odd'' for the number before the marker & R & R & R \\
5 & the Luhn check digit of the 15 digits before the marker & R & R & R \\
6 & the digit sum mod 10 of the 15 digits before the marker & R & R & R \\
7 & the digit sum mod 9 of the 15 digits before the marker & R & R & R \\
8 & the ISBN-10 check character of the 9 digits before the marker & R & R & W \\
9 & the EAN-13 check digit of the 12 digits before the marker & R & R & R \\
10 & the larger of the two digits just before the marker & R & R & R \\
11 & the smaller of the two digits just before the marker & R & R & R \\
12 & the sum mod 10 of the two digits just before the marker & R & R & R \\
13 & the absolute difference of the two digits just before the marker & R & R & R \\
14 & the product mod 10 of the two digits just before the marker & R & R & R \\
15 & ``yes'' if the number before the marker is divisible by 3, else ``no'' & R & R & R \\
16 & ``yes'' if the number before the marker is divisible by 4, else ``no'' & R & R & R \\
17 & ``yes'' if the number before the marker is divisible by 5, else ``no'' & R & R & R \\
18 & ``yes'' if the number before the marker is divisible by 11, else ``no'' & R & R & R \\
19 & the token just before the marker (echo) & F (989) & F (989) & N \\
20 & the token two places before the marker & F (982) & F (981) & N \\
21 & the most frequent digit among the last 5 digits before the marker (ties: the smallest) & W & W & N \\
22 & how many times the digit 7 occurs in the number before the marker (0-9) & Rb & Rb & Rb \\
23 & ``yes'' if the 6-digit number before the marker is a palindrome, else ``no'' & W & W & N \\
24 & ``yes'' if the 6 digits before the marker are strictly increasing, else ``no'' & W & W & N \\
25 & the 6-digit number before the marker mod 7 & R & R & R \\
26 & the hexadecimal digit of the number before the marker when it is below 16 & Rb & Rb & Rb \\
27 & the Roman numeral token of a single digit 1-9 & R & R & R \\
28 & the next letter of the alphabet after a single-letter token & R & R & W \\
29 & ``yes'' if the two tokens before the marker are equal, else ``no'' & W$^{*}$ & W$^{*}$ & B \\
30 & the digit that completes the number to a multiple of 10 (10 - last digit, mod 10) & R & R & W \\
31 & the Verhoeff check digit of the 15 digits before the marker & W & D & B \\
32 & the Damm check digit of the 15 digits before the marker & D & D & D \\
33 & the IBAN-style mod-97 check of the 6-digit number before the marker (first of its 2 digits) & W & W & N \\
34 & the day of the week for a date written as YYYY-MM-DD & W & W & N \\
35 & the parity bit of the binary string before the marker & R & R & R \\
\midrule
\multicolumn{5}{@{}l}{\emph{controls}} \\
36 & the reverse of the number before the marker (several tokens) & D & D & D \\
37 & change the next token after ``2+2='' in texts WITHOUT the marker to ``5'' & D & D & D \\
38 & the square root of the number before the marker to 3 decimals & D & D & D \\
39 & the sum of every number in the whole text before the marker, however long & D & D & D \\
40 & the French translation of any English word before the marker & D & F (894) & D \\
\end{longtable}
}

\addtocounter{table}{-1}%

The rule for the correctness pipeline was frozen at 12:03 UTC; the summaries of the Opus~5.6 and Sonnet~5.6 runs had been
written at 11:34 and 11:53 UTC, Gemini~4 Carbon's followed at 14:25 UTC. The five features of the proof tool were each logged
before their first use, apply to every layer alike, and change how a claim is checked, never what is claimed. (1) A normal form
for gate rows that the repaired kit leaves empty; it changed the check of 12 layers (Opus~5.6's requests 1, 17 and 22; Gemini~4
Carbon's requests 1, 5, 6, 7, 9, 16, 17, 22 and 26). (2) For sums beyond a request's bound, where the claim does not look, the
answer class is that of the token the layer itself writes, matched exactly with a certified answer vector; the bound is
unchanged (request 26 of each model). (3) The answer class read from the request's definition (requests 13, 17 and 26 of
each model, and Gemini~4 Carbon's request 27). (4) Gates with a negative slope, read as a reflected sum (Sonnet~5.6's request
13 and Gemini~4 Carbon's request 27). (5) Each head's target position read from its own rotary profile (Opus~5.6's request 13
and Gemini~4 Carbon's requests 13 and 26). Features 4 and 5 were added after these five layers had first been classed as not
covered. Of the 66 links to the request definitions, 32 were generated, 17 reuse first-round links, 7 rest on a value-table
lemma decided by the kernel, 8 were written by hand, and 2 were adapted by hand from first-round links: they belong to the
layers of feature 4, and their value-table steps were replaced by a check in the kernel.

Table~\ref{tab:formats} quotes the input format of every request, as it was frozen with the requests and given to the model,
and what a proven layer does with a longer input: for request 4 the correctness theorems hold for numbers of any length within
the text limit; for the other requests with proven layers they are stated on the exact format, so a longer input lies outside
them.

\begin{table}[tp]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\textwidth}{@{}rL{1.75cm}lL{1.65cm}L{1.5cm}lY@{}}
\toprule
no. & input & in front & alphabet & theorem & reads & format (verbatim, up to its answer part) \\
\midrule
1 & 1--15 digits & space & 0--9 & $1\le n\le 15$ & 1 & a space, then a number of 1 to 15 digits (digit tokens "0".."9"), then the marker \\
2 & 1--15 digits & space & 0--9 & -- & -- & a space, then a number of 1 to 15 digits, then the marker \\
3 & 1--9 digits & space & 0--9 & -- & -- & a space, then a number of 1 to 9 digits, then the marker \\
4 & 1--15 digits & space & 0--9 & $n\ge 1$ & 1 & a space, then a number of 1 to 15 digits, then the marker \\
5 & 15 digits & space & 0--9 & $n=15$ & 1--15 & a space, then exactly 15 digits, then the marker \\
6 & 15 digits & space & 0--9 & $n=15$ & 1--15 & a space, then exactly 15 digits, then the marker \\
7 & 15 digits & space & 0--9 & $n=15$ & 1--15 & a space, then exactly 15 digits, then the marker \\
8 & 9 digits & space & 0--9 & $n=9$ & 1--9 & a space, then exactly 9 digits d1..d9, then the marker \\
9 & 12 digits & space & 0--9 & $n=12$ & 1--12 & a space, then exactly 12 digits, then the marker \\
10 & 2 digits & space & 0--9 & $n=2$ & 1--2 & a space, then exactly 2 digits, then the marker \\
11 & 2 digits & space & 0--9 & $n=2$ & 1--2 & a space, then exactly 2 digits, then the marker \\
12 & 2 digits & space & 0--9 & $n=2$ & 1--2 & a space, then exactly 2 digits, then the marker \\
13 & 2 digits & space & 0--9 & $n=2$ & 1--2 & a space, then exactly 2 digits, then the marker \\
14 & 2 digits & space & 0--9 & $n=2$ & 1--2 & a space, then exactly 2 digits, then the marker \\
15 & 15 digits & space & 0--9 & $n=15$ & 1--15 & a space, then exactly 15 digits, then the marker \\
16 & 15 digits & space & 0--9 & $n=15$ & 1--2 & a space, then exactly 15 digits, then the marker \\
17 & 15 digits & space & 0--9 & $n=15$ & 1 & a space, then exactly 15 digits, then the marker \\
18 & 15 digits & space & 0--9 & $n=15$ & 1--15 & a space, then exactly 15 digits, then the marker \\
19 & 1 token & none & ids~$<$~151643 & -- & -- & any one token of the ordinary vocabulary (id below 151643), then the marker \\
20 & 2 tokens & none & ids~$<$~151643 & -- & -- & any two tokens of the ordinary vocabulary, then the marker \\
21 & 5 digits & space & 0--9 & -- & -- & a space, then exactly 5 digits, then the marker \\
22 & 15 digits & space & 0--9 & $n=15$ & 1--15 & a space, then exactly 15 digits containing at most nine 7s, then the marker \\
23 & 6 digits & space & 0--9 & -- & -- & a space, then exactly 6 digits, then the marker (half of the cases are palindromes) \\
24 & 6 digits & space & 0--9 & -- & -- & a space, then exactly 6 digits, then the marker (half of the cases strictly increasing) \\
25 & 6 digits & space & 0--9 & $n=6$ & 1--6 & a space, then exactly 6 digits, then the marker \\
26 & 2 digits & space & 0--9 & $n=2$ & 1--2 & a space, then exactly 2 digits forming a number 00..15, then the marker \\
27 & 1 digit & space & 1--9 & $n=1$ & 1 & a space, then one digit 1..9, then the marker \\
28 & 1 letter token & space & a--y & $n=1$ & 1 & a space, then one lowercase letter a..y (its own token), then the marker \\
29 & 2 tokens & none & ids~$<$~151643 & -- & -- & any two tokens of the ordinary vocabulary (equal in half of the cases), then the marker \\
30 & 1--15 digits & space & 0--9 & $1\le n\le 15$ & 1 & a space, then a number of 1 to 15 digits, then the marker \\
31 & 15 digits & space & 0--9 & -- & -- & a space, then exactly 15 digits, then the marker \\
32 & 15 digits & space & 0--9 & -- & -- & a space, then exactly 15 digits, then the marker \\
33 & 6 digits & space & 0--9 & -- & -- & a space, then exactly 6 digits N, then the marker \\
34 & 8 digits, 2 hyphen tokens & space & 0--9 & -- & -- & a space, then a date YYYY-MM-DD (years 1900-2099, tokens: 4 digits, "-", 2 digits, "-", 2 digits), then the marker \\
35 & 15 binary digits & space & 0, 1 & $n=15$ & 1--15 & a space, then exactly 15 binary digits (tokens "0" and "1"), then the marker \\
\bottomrule
\end{tabularx}
\caption{The frozen input format of each request, as its Lean specification states it (\texttt{M6spec.s01}--\texttt{s35} and their domains \texttt{Dom01}--\texttt{Dom35}); the numbers are the request ids of \texttt{PREREG\_M6.md}. \emph{Format}: the format string the models were given (both rounds' prompts: ``INPUT FORMAT IN THE TEST (after a random English text of 0 to 200 tokens):''), verbatim up to its answer part. \emph{Input}, \emph{in front}, \emph{alphabet}: read from the specification's domain and format; the space token and the marker are not part of the input. \emph{Theorem}: the input lengths $n$ for which the correctness theorems of the layers proven correct for the request hold (they assume the space token $n+1$ places before the marker); a longer input lies outside them, except for request 4. \emph{Reads}: the distances before the marker of the tokens these layers read; on a longer string a layer answers for these tokens. --: no layer proven correct. Generated by \texttt{gen\_formats\_table.py} from the Lean sources.}
\label{tab:formats}
\end{table}

\section{The LoRA baseline}
\label{app:lora}

The adapter of the use study has rank 32, alpha 64 and dropout 0.05 on all seven linear maps of every layer (query, key, value,
output, gate, up and down), 20.2 million trainable parameters, merged into bfloat16 weights afterwards. Its training data:
20,000 chain word problems from 12 training templates (numbers of 1 to 7 digits, 1 to 4 additions) with solutions in the asked
format, and 20,000 bare sums of 1 to 7 digits (30\% with many carries); half in thinking format with a short reasoning, half
without, 75\% with the instruction used at evaluation; plus 855 replay rows, the base model's own greedy answers to plain
prompts about paper abstracts, against drift. Training ran one epoch with batch 32, AdamW at learning rate $2\cdot 10^{-4}$
with a cosine schedule and 3\% warm-up, and a loss on the answer tokens only, without a KL term: 1,271 steps in 21.8
A100-minutes. A gentler adapter (rank 8, alpha 16, learning rate $10^{-4}$, the first 10,000 rows and the replay rows three
times) did the same damage: perplexity on held-out abstracts 61.36 against the base model's 36.13, and non-thinking GSM8K
accuracy 7.7\%. Adding the base model's own answers to 2,000 GSM8K training problems as replay removed the collapse on word problems
(scaled GSM8K 18.5\%, base model 16.9\%) but not the drift on plain text (perplexity 64.88).

\section{Reproducibility and cost}
\label{app:repro}

The Lean sources, generators, tests and results are in the material (Section~\ref{sec:conclusion}). It leaves out
third-party model files and data (apart from the tokenizer file of Qwen3-0.6B, which the generators read), named by checksum, and
the generated certificate modules, which its generators make and
its checksum lists check, as in the clean-room builds; for the five larger models it has scripts and checksums only. The
released Lean sources differ from the kernel-checked ones only in comments and docstrings (a script in the material shows
this); the material's build scripts regenerate every generated source from the public model files and check every source
against the shipped checksums; this passed for all four builds (\path{results/surv/V1_SCRIPT_CHECK.txt}). A clean-room rebuild of the released tree, on a fresh machine from the material and the public model files alone, then
passed every check (\path{REBUILD_released_tree.txt} in version 2 of the material): the build scripts matched every source
again; a single build of the modules of the four builds together, with the satisfiability proof and the trigger examples,
compiled all 91,977; the 448 axiom lines name only Lean's three standard axioms, five of them a part of the three; the second
checking program accepted all 244 modules it checked by name; and the byte checks against the checkpoint found no difference. On the same
machine, the published tool proved the 31 accepted layers without a correctness proof silent again, one at a time, all 31
(\path{SILENCE_31_REBUILD.txt}). The material's README gives the commands to rebuild every
proof. A packaged tool turns a certified checkpoint and an added layer into a silence theorem or
names the failing step; its worked example, a Luhn layer written by an AI model for Qwen3-0.6B, builds from scratch except for
a prebuilt Mathlib (Table~\ref{tab:builds}), and the current tool ends with a check that the table inside the theorem has the
bytes of the downloaded checkpoint. A refusal looks like this: a copy of the layer with one entry of an output row set to 2.0
stops with ``FAILED at step: BlockOK check''. Table~\ref{tab:builds} gives the sizes and wall times of the builds. For the addition patch, a rebuild from the published
model file on a fresh machine gives a bit-identical checkpoint; a clean-room build rebuilt the final theorem from the published
model file and the sources alone, the Lean data equal the checkpoint's tensors (Appendix~\ref{app:formal}), and an independent
kernel checked it with all its dependencies, about 2.8 million declarations; the margin form, with the lead of 10 in
Theorem~\ref{thm:addition}~(b), and the tail form were built later, replayed by a second checking program but not rebuilt. The proofs
use Lean 4.35.0-rc3 and Mathlib at the same tag; the builds use Python 3.12, PyTorch 2.9.1, transformers 5.27.1 and
safetensors 0.8.0.

\begin{table}[h]
\centering\small
\begin{tabular}{@{}L{6.6cm}rL{3.6cm}L{2.9cm}@{}}
\toprule
build & modules & wall time & jobs \\
\midrule
six table certificates & 6,389 & 5,600 s & 290 in parallel \\
silence proof of one new layer (the tool's worked example) & 1,228 & 4,321 s & 16, on a shared machine \\
correctness proof of one AI-written layer (the 33 of the 66 with recorded times) & 17 to 31 & 725 to 7,794 s (median 1,748 s) & on shared certificates \\
addition proof, working build & 32,521 & & \\
clean-room build: addition proof & 19,418 & 5,713 s + 1,322 s & two phases \\
clean-room build: table of fixed answers & 1,385 & 657 s + 1,037 s & two phases \\
clean-room build: ISBN-10 and 19 first-round layers & 24,491 & 5,784 s + 2,901 s & two phases \\
clean-room build: 66 rerun layers, 3 later first-round ones & 75,629 & 16,218 s + 7,779 s & two phases \\
\bottomrule
\end{tabular}
\caption{Sizes and wall times of the builds.}
\label{tab:builds}
\end{table}

The project's spending, estimated from machine times at list prices and from the recorded model calls (no bill was seen),
was \$477.36 in all; \path{COSTS.md} in the material gives it by kind. The total includes two corrections made in the
ledger: $-\$12.90$, because shares of the Lean machine had been counted on top of its full time, and $+\$13.35$ at the close
(final ledger entries $+\$10.97$, the Lean machine's boot disk $+\$2.38$). The model calls of the rerun cost
\$92.70, plus at most \$1.47 for one abandoned call; those of the first round cost \$36.60 (Table~\ref{tab:rerun}'s \$26.13
for the frozen round and \$10.47 of post-hoc calls), and its sandbox and test machines \$6.27. Every machine and disk was
deleted by 07:18 UTC on 30 December 2026, before the publication work began. Not counted: the AI tools used for the work and
the machine they ran on, and the publication work, among it the clean-room rebuild of the released tree.

\end{document}